\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Mask accuracy and parallel sampling depth},
pdfsubject={Adaptive sampling, training masks and imperfect conditionals}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\KL}{D_{\rm KL}}
\newcommand{\TV}{d_{\rm TV}}

\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\mathop{\rm d}\nolimits}

\newcommand{\F}{\mathbb F}

\newcommand{\eL}{\exp(-L)}
\newcommand{\Dblk}{D(n,L)}

\newcommand{\Rsize}{\mathcal R_{\rm size}}
\newcommand{\Rrate}{\mathcal R_{\rm rate}}

\newcommand{\Unif}{\operatorname{Unif}}

\hypersetup{pdfauthor={Kunal Tyagi}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Mask accuracy and parallel sampling depth\par}
\vspace{.52em}
{\large How the training masks change the cost of generation\par}
\vspace{.7em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\vspace{.3em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
Suppose a masked predictor has excess log loss at most $e^{-L}$ at every number of visible positions. How many adaptive rounds are needed to draw one sample? Consider independent blocks, each governed by one of two given probability laws. Only the choices are unknown. Exact predictions suffice in one round. With the stated loss guarantee and polynomially many queries per round the worst-case depth at constant total variation error is
$\Theta((n/(L\log n))^{1/3})$
for $100\log n\le L\le n^{1-\delta}$ and fixed $0<\delta<1$. This includes stretched-exponentially small losses. For the upper bound we locate masks that distinguish each pair of hypotheses, change the reveal rate inside one block, and enumerate a few unresolved choices in parallel. The lower bound combines ordered reveal thresholds with an approximate predictor that withholds answers on rare events. The same obstruction yields polynomial depth even with sibling probability ratios at most two. Testing masks within individual blocks restores one-round generation. One query per block attains the minimax loss dependence up to constants. Coherence of the prediction table also restores one round in the product model. With up to $m$ public alternatives per block, $2\le m\le n$, the sharp common-rate depth becomes $\Theta((n\log m/(L\log n))^{1/3})$ even for binary sites.
\end{abstract}

\section{Introduction}

A masked predictor can be evaluated at every level of corruption and pass every test to high accuracy. Which computations does such a guarantee license? One can expose the variables in random order, predicting the next variable from the preceding ones. The chain rule then gives a small error for the distribution of the whole word. This consumes one adaptive round per symbol. A fast sampler might submit thousands of questions in parallel, including questions about contexts that it has never generated. The average training guarantee does not cover all such questions equally.

Consider a sequence partitioned into independent blocks. For each block an algorithm receives two candidate probability laws. It may examine their full tables. It knows neither the correct choice in any block nor any samples from the correct laws. Instead it can query a predictor of individual coordinates under the joint law. We study a single output averaged over the randomness of the sampler. No token is ever required to remain fixed. Our cost is the number of adaptive batches of polynomial size with arbitrary local computation.

The simple form of the unknowns isolates a computational issue. With exact predictions, one can distinguish the alternatives in each block by a single question about a context possible under both. The questions for all blocks can be asked at once. If only prediction loss is controlled, the right questions about one block may have to include realistic observations of many others. Supplying these can require knowing their correct laws first.

\paragraph{Results.}
We determine the minimax depth for the entire class of binary choices, including arbitrary overlaps between candidate distributions. We give a separate hard family where even the dependence between siblings in a balanced tree is bounded by a factor of two. Finally we compare training masks on exactly the same targets. A small fraction of questions about isolated blocks changes the worst-case guarantee to one round. These are statements about what a risk bound implies. They make no prediction that optimization will select the most adverse predictor satisfying it.

\paragraph{What is supplied.}
The lower bounds give the sampler the partition and every candidate law. They also apply when the sampler is given less information about the same instances. The upper bounds exploit this information and may enumerate whole tables. Section~\ref{sec:runtime} provides a polynomial local implementation for the isolated-block objective given fixed-order autoregressive access. This is a different computational guarantee from the common-rate table bound.

A review of the earlier draft observed that coherence controls every isolated block by the global KL divergence. The same initial bound also appears in \cite{coupled}. Section~\ref{sec:coherent} gives that argument, sharpens its error dependence and quantifies the necessary order discrepancy. Section~\ref{sec:multi} groups multiple alternatives by the connected components of their visible-law distances. Following a branch costs only the log ratio of its parent and child sizes. A matching lower bound stores several hidden bits in one binary block.

\paragraph{Proof ideas.}
The upper bound assigns to each block a reveal rate at which its two marginal laws have just begun to separate. Somewhere below that rate one symbol must distinguish the alternatives on contexts with enough common probability. We query that symbol at its own rate inside the block. Elsewhere we reduce the reveal rate so the unresolved alternatives are nearly indistinguishable. This change of mask distribution is inexpensive for small blocks. For the remaining large blocks we explicitly guess several choices in parallel.

The lower bound uses public linear observations of a single hidden bit in each block. With random masks the ability to read that bit changes sharply with the fraction of coordinates revealed. Different blocks have different transition locations. Following the progressive simulation argument of Kou and Wang \cite{kou}, we require a sampler to supply observations consistent with earlier choices before the predictor discloses a later one. In the masked setting we can measure the loss of this modification at each individual mask size. The upper and lower bounds have the same dependence on prediction error and sequence length.

\section{Experiment and main result}\label{sec:experiment}
Write $\TV(P,Q)=\frac12\sum_x|P(x)-Q(x)|$. All logarithms are natural unless indicated. There are $n$ positions with finite alphabets. Partition them into $M$ nonempty public blocks $B_j$ of sizes $b_j$. For each block two laws $P_{j,0},P_{j,1}$ are known. The unknown target is
\[
          P_\theta=\bigotimes_{j=1}^M P_{j,\theta_j},
               \qquad \theta\in\{0,1\}^M .
\]
The vector $\theta$ is fixed. The laws can coincide, have intersecting supports or be mutually singular. We allow exact arithmetic and arbitrary local computation with these finite laws. We charge for calls to a fixed table $q_i(\cdot\mid x_S)$ with $i\notin S$. A call returns a probability vector. Answers need not be consistent with a single joint distribution. The algorithm receives no training examples. All questions in a round are chosen before any answer in that round is read.

For a supported context set
\[
 \ell_i(S,x_S)=\KL\big(P_\theta(X_i\in\cdot\mid X_S=x_S)
                              \,\|\,q_i(\cdot\mid x_S)\big).
\]
This is excess log loss in nats. On null contexts any answer is allowed. Define
\begin{align*}
 \Rsize &=\max_{0\le s<n}\ \E_{i,S,X}\,\ell_i(S,X_S),
       && S\text{ uniform of size }s\text{ outside }i,\\
 \Rrate &=\sup_{0\le p\le1}\ \E_{i,S,X}\,\ell_i(S,X_S),
       && S\text{ includes each site outside }i\text{ iid at rate }p .
\end{align*}
In both definitions $i$ is a uniformly random position and $X\sim P_\theta$ is independent of the mask. In particular $\Rrate\le\Rsize$. If $\Rsize\le\eL$, random-order sequential sampling has forward KL at most $n\eL$ by conditioning on the order and using the chain rule. The training guarantee by itself therefore suffices for eventual generation in the range below.

\begin{theorem}[Sharp depth for independent binary choices]\label{thm:main}
Fix $0<\delta<1$. For sufficiently large $n$ and
$100\log n\le L\le n^{1-\delta}$, set
\[
                   \Dblk=\left(\frac n{L\log n}\right)^{1/3}.
\]
\begin{enumerate}
\item With exact predictions on supported contexts, one round of at most $n$ queries suffices to sample exactly.
\item If $\Rrate\le\eL$, there is a randomized sampler with at most $n$ single-site queries in total and $O_\delta(\Dblk)$ rounds whose output law has TV error at most $n^{-3}$.
\item Fix any $a\ge1$. For some $c_a>0$, any sampler using fewer than $c_a\Dblk$ rounds and at most $n^a$ queries per round has worst-case TV error $1-o(1)$. This holds already on binary affine laws with fair individual coordinates. The hard predictor has expected loss at most $\eL$ for \emph{every} target position and \emph{every} visible count, averaging over the mask at that count and the true data.
\end{enumerate}
\end{theorem}

Thus the same order holds under either risk criterion at any fixed target error in $(0,1)$. Returning all masked coordinates for each submitted context changes the width by at most a factor $n$, which leaves the conclusion unchanged for polynomial width. For example $L=100\log n$ gives depth of order $(n/\log^2 n)^{1/3}$, and $L=n^{1/4}$ gives order $n^{1/4}/(\log n)^{1/3}$. The result is asymptotic and the hard instances at useful finite accuracies can be large.

\begin{proof}[Exact case]
For a pair of distinct block laws, take any ordering and the first prefix at which their marginals differ. The preceding prefix has the same marginal under both. On some positive assignment of that prefix the two next-symbol vectors differ. Ask this question without any exterior context. Independence gives the correct answer in the joint experiment. One simultaneous question per distinct pair identifies all required choices. Draw from the resulting product by local computation.
\end{proof}

\section{A question that distinguishes overlapping laws}\label{sec:probe}

Consider one block of size $b$. Write $P_0,P_1$ for the hypotheses and $P_{h,S}$ for their marginals. For a subset $S$ of this block put
\[
       d(S)=\TV(P_{0,S},P_{1,S}),\qquad F(p)=\E_{S\sim p}d(S),
\]
where the sites are included independently at rate $p$. Since marginalization contracts TV, $F$ is nondecreasing, $F(0)=0$, and $F(1)$ is the full discrepancy. Set $\tau=n^{-6}$. If $F(1)\le\tau$ declare the block inactive and later sample its first law. Otherwise let $p_j$ be the first rate where $F(p_j)=\tau$. This number lies in $(0,1)$ and $p_j\ge\tau/b$ since $F(p)\le\Pr(S\ne\varnothing)\le bp$.

\begin{lemma}[A public probe]\label{lem:probe}
For each active block there exist a position $i$, a rate $0<u\le p_j$ and a public distribution $\Lambda$ on visible sets $S$ in that block excluding $i$ and their assignments $z$ such that
\begin{enumerate}
\item On the support of $\Lambda$ both hypotheses assign positive mass to $z$ and the two conditional laws at $i$ differ in TV by at least $\gamma=\tau/(2b)$.
\item For either $h=0,1$ the density of $\Lambda$ with respect to drawing the mask at rate $u$ and the assignment from $P_{h,S}$ is at most $1/\gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
Differentiate the expectation defining $F$, first giving each coordinate its own inclusion probability and then varying all of them together. This yields
\[
     F'(u)=\sum_i \E_{S\sim u,\ i\notin S}
                  \big[d(S\cup\{i\})-d(S)\big]
\]
where each expectation draws only the other sites. Some $0<u<p_j$ has derivative at least $\tau/p_j\ge\tau$, and some summand is at least $\tau/b$.

For this $i$ and a fixed $S$ let $w_S(z)=\min_h P_{h,S}(z)$. Write $v_S(z)$ for the conditional TV gap, set to zero when $w_S(z)=0$. Then
\[
          d(S\cup\{i\})-d(S)\le\sum_z w_S(z)v_S(z).
\]
Indeed, couple the common part of the two context laws on the diagonal. Within that part couple the two next tokens maximally. Count everything else as a mismatch. This gives the stated upper bound on joint TV. Averaged over $S$, the right side is at least $2\gamma$. Terms with $v_S(z)<\gamma$ contribute at most $\gamma$. Use the measure
\[
 \Pr_u(S)\, w_S(z)\ind_{\{v_S(z)\ge\gamma\}}
\]
normalized to a probability. Its mass before normalization is at least $\gamma$, and $w_S$ is bounded by each hypothesis marginal.
\end{proof}

The proof accounts for the probability of the visible values as well as the probability of their locations. Merely identifying a mask at which the alternatives differ would not control the probability of querying an unusual assignment.

\subsection{Changing the mask rate in one block}
Draw the interior of the query from Lemma~\ref{lem:probe}. Draw all positions outside that block at a common rate $v\in(0,u]$. In the analysis first use the actual laws to generate exterior assignments. Predict the bit by the closer of the two conditional vectors in TV, breaking ties by a fixed rule. The true conditional on the complete context equals its local conditional by independence. If the decision is wrong then
\[
             \ell_i(S,X_S)\ge \gamma^2/2
\]
by the triangle inequality and Pinsker's inequality. Here $S$ in $\ell_i$ includes the exterior mask.

Let $\mathbb P_v$ denote the ordinary test distribution at position $i$ with a common rate $v$ and truthful data. If $\Rrate\le\eL$, the expected loss on this one position is at most $n\eL$. Define the error event to be false off the set of interior contexts with both laws supported and gap at least $\gamma$. Its probability under $\mathbb P_v$ is at most $2n\eL/\gamma^2$.

Let $W$ be the density of the proposed question with truthful exterior relative to $\mathbb P_v$. By Lemma~\ref{lem:probe} and independence,
\begin{align}
 \E_v W^2
 &\le \gamma^{-2}
   \left(\frac{u^2}{v}+\frac{(1-u)^2}{1-v}\right)^{b-1}
 \nonumber\\
 &\le\gamma^{-2}\exp\!\left(\frac{b(u-v)^2}{v(1-v)}\right).
 \label{eq:shift}
\end{align}
This is the second moment of the likelihood ratio for changing only the $b-1$ interior mask probabilities, with an extra factor for selecting a distinguishing context. Apply Cauchy--Schwarz to the event of a wrong decision. Whenever
\begin{equation}\label{eq:budget}
                       \frac{b(u-v)^2}{v(1-v)}\le L/8,
\end{equation}
the error probability under the proposed questions with truthful exterior is at most
\begin{equation}\label{eq:err}
             \sqrt{2n}\,\gamma^{-2}e^{-7L/16}\le n^{-20}
\end{equation}
for sufficiently large $n$, since $\gamma\ge n^{-7}/2$ and $L\ge100\log n$.

\paragraph{Using unknown exterior laws.}
We can draw a truthful exterior in every previously identified block and in every block whose bit we guess correctly. For any unresolved block $k$ with $F_k(v)\le\tau$, use candidate zero to sample its visible values. The TV error of the joint mask and these values is at most $F_k(v)\le\tau$, by conditioning on the mask. This also holds for inactive blocks. Product coupling over all such blocks gives an extra error of at most $n\tau$. It covers queries that become impossible under the true law. No accuracy assumption is made on answers to those queries.

\section{How many blocks can be resolved at once?}\label{sec:grid}
Set
\[
 B=\left(\frac{n^2L}{\log^2 n}\right)^{1/3},
 \qquad \lambda=\frac{L}{8B},\qquad
 s=\left\lfloor\frac13\log_2 n\right\rfloor .
\]
Call a block small if $b_j\le B$. Order all active blocks by increasing $p_j$. Beginning at the first remaining value $p$, take all remaining values up to
\begin{equation}\label{eq:grid}
                          p+\sqrt{\lambda p(1-p)}
\end{equation}
as one interval, and continue with the first unassigned value.

\begin{lemma}\label{lem:grid}
There are $O(\log n+\sqrt{B/L})$ intervals.
\end{lemma}
\begin{proof}
We have $\lambda=o(1)$ in the stated range. For $p<\lambda$, the next starting value is at least $(1+1/\sqrt{2})p$ for large $n$. The first value is at least $n^{-7}$. For $p\ge\lambda$, \eqref{eq:grid} is at most $2p$. If another starting value exists, the integral of $[x(1-x)]^{-1/2}$ from $p$ to \eqref{eq:grid} is at least $\sqrt{\lambda/2}$, since the denominator there is at most $\sqrt{2p(1-p)}$. The intervals do not overlap except possibly at endpoints. The integral on the whole unit interval is $\pi$.
\end{proof}

\paragraph{Algorithm for an interval starting at $p$.}
All earlier intervals have already been processed. At each question use an independent interior draw from Lemma~\ref{lem:probe} and draw the exterior with the rules below. Estimated bits in previous rounds are treated as known.
\begin{enumerate}
\item In one batch process all small blocks in the interval. For target block $j$ take $v=\min(p,u)$ as exterior rate. Use candidate zero in every remaining exterior block. Every unresolved active block has threshold at least $p$, and
\[
       u>p\ \Longrightarrow\
       b_j(u-v)^2\le B(p_j-p)^2\le (L/8)p(1-p).
\]
Thus \eqref{eq:budget} holds, including when $u\le p$. All small blocks in the interval can now be marked resolved.
\item Sort its large blocks by $p_j$ and process successive batches of up to $s$ blocks. For target $j$ set $v=u$. For each possible assignment of bits to the preceding members of this batch, include a question using those choices in the corresponding exterior blocks. In later blocks use candidate zero. Their thresholds are at least $p_j\ge v$. After receiving all replies, go through the batch in order. For each decision read only the answer indexed by the preceding decisions in this batch.
\end{enumerate}

\begin{proof}[Upper bound of Theorem~\ref{thm:main}]
For analysis imagine that every preceding decision has been supplied correctly. Across all the speculative questions there is one such history for each active block. Preassign the randomness of every probe and couple to this ideal history until the first error. On the ideal history each decision has error probability at most $n^{-20}+n\tau$ by \eqref{eq:err} and the exterior coupling. The algorithm uses the same answers until its first error. A union bound thus costs at most $n(n^{-20}+n\tau)$. On correct identification the output can be coupled to the desired law with an additional error at most $n\tau$ from inactive blocks. Use fresh randomness for the final product draw. This proves the claimed TV bound.

Each small block costs one question. Each large block costs at most $2^s\le n^{1/3}\le B$ questions and contains more than $B$ sites. Thus the total is at most $n$. Small-block batches and partial large-block batches cost at most two rounds per interval. Full batches cost at most $n/(Bs)$. The identities
\[
      \sqrt{B/L}=\Dblk,\qquad
      n/(B\log n)=\Dblk
\]
and $\log n=O_\delta(\Dblk)$ give the result.
\end{proof}

\paragraph{Computational scope.}
The algorithm can enumerate all subsets and all visible assignments for a given block. Its local cost can be exponential in block size. The polynomial count concerns masked queries alone. Thresholds and derivatives can be computed from finite polynomials with known coefficients. If the input tables are rational one can also use a rational mesh. For instance use the last point with $F\le\tau$ on a grid of step $n^{-9}$, retaining at least $\tau-n^{-8}$ because $F$ is $b$-Lipschitz. A grid interval of sufficient average slope then gives a point of large derivative, which can be approximated with slack by continuity. Halving the probe gap changes none of the asymptotic conclusions.

\section{How inaccurate predictions can force a sequence of decisions}\label{sec:gate}

We first give the lower bound argument for a general collection of binary blocks with a particular property. In each block the two possible laws have disjoint full supports. On every subset of positions their marginals are either equal or have disjoint supports. Call the subset \emph{revealing} in the second case. This is a public monotone property of a mask. Write $f_j(p)$ for the probability that a rate-$p$ mask in a stage-$j$ block is revealing. There are $d$ stages with $r$ blocks in each, and we use the same pair of public laws within each stage. The bit choices of the $dr$ blocks need not agree. Padding positions are independent fair bits with no unknowns.

A question about a block is \emph{pivotal} if the visible subset inside it is nonrevealing and adding the target position makes it revealing. At any supported pivotal context the two possible next-bit predictions are different point masses. To see this, the context has the same positive probability under both laws and the extended marginals have disjoint supports. When the token is binary the supports must be opposite singletons.

\paragraph{A fixed prediction table.}
Use the conditional from the equal mixture of the two public laws in the queried block, ignoring exterior values. This is the default, with a fair answer if the local context has zero probability under the mixture. Change the default only when the following conditions hold.
\begin{quote}
The query is pivotal with a supported local context, and in every earlier stage the visible positions in every block reveal its bit and have values compatible with the true bit. In this case use the conditional from the correct local law.
\end{quote}
Incompatible earlier assignments fail the test. No later bit enters it. This specifies answers on null contexts as well. For padding give the fair answer. On genuine contexts at nonpivotal positions the default is exact. Indeed if the local context reveals the bit the mixture infers it, and if even the extended context fails to reveal it the two joint marginals there agree. At a pivotal position the default is fair and its excess loss is $\log 2$. Only a failure of the earlier-stage test at a pivotal position can cost anything.

\begin{lemma}[Risk from separated transitions]\label{lem:trans}
For every $j>1$ suppose there is $s_j\in[1/4,3/4]$ satisfying $f_j(s_j)\le\zeta$ and $1-f_i(s_j)\le\zeta$ for all $i<j$. For every position and every fixed visible count, expected excess log loss is at most
\[
                          n(4+dr)\zeta\log 2.
\]
\end{lemma}
\begin{proof}
For iid masks at $p\le s_j$, the probability of revealing the queried bit after adding the target is at most $f_j(s_j)/s_j$ by monotonicity and conditioning that site to be present. At $p\ge s_j$ a union bound over all earlier blocks gives at most $dr\zeta$ for any of them failing to reveal its bit. The first stage has no such failures. For a given count $m$ use $p=m/(n-1)$. The probability of seeing exactly $m$ other sites is at least $1/n$, since $m$ is a mode of the binomial distribution. The endpoints are deterministic. Conditioning gives the asserted bound.
\end{proof}

\begin{lemma}[Progressive simulation]\label{lem:sim}
Assume the hidden bits are chosen independently and fairly once to specify the instance. For a sampler of width $Q$ and $t<d$ adaptive rounds the average probability of a word in the target support is at most
\begin{equation}\label{eq:prog}
                              (1+tQ)2^{-r}.
\end{equation}
\end{lemma}
\begin{proof}
We specialize the progressive simulation argument of Kou and Wang \cite[Lemma A.13]{kou}. Run the algorithm with a simulated table that in round $j$ gives the actual answers about stages through $j$, and the public default for questions about later stages. Use the same random tape in the real and simulated runs. The simulated list for round $j$ depends only on the tape and the bits of stages strictly earlier than $j$. For a question about a later stage to elicit anything different, its context must specify a compatible value for every bit in stage $j$. Whether it specifies any vector at all, and which vector, is determined by that question and the public laws. The chance of a match is at most $2^{-r}$. Union bound over the simulated lists without conditioning on earlier agreement.

The simulated output is independent of the final-stage vector. A fixed word is compatible with at most one such vector. Its chance of being supported is at most $2^{-r}$. Adding the transcript mismatch probability proves \eqref{eq:prog}.
\end{proof}

The argument allows the sampler to know the ordering of all stages, the entire construction of the prediction table as a function of the unknown bits, and every reveal curve. It allows arbitrary guesses and arbitrary changes to proposed words. When $r=\lceil(a+4)\log_2 n\rceil$, $Q\le n^a$ and $t<d\le n$, the success probability in \eqref{eq:prog} vanishes. Some fixed instance has TV error $1-o(1)$ by testing its support.

\section{A matching lower bound}\label{sec:dense}

In the next construction the probability of revealing one bit changes on a scale set by binomial fluctuations. For stage $j$ choose a public $b\times k_j$ binary matrix $A_j$. A block is the vector
\begin{equation}\label{eq:lin}
                   A_j(\theta_{j,l},U)^{\mathsf T}
                   \quad\text{over }\F_2 ,
\end{equation}
where $U$ consists of $k_j-1$ fresh independent fair bits, and $\theta_{j,l}$ is the fixed unknown choice in block $l$ of stage $j$. Use the same matrix at all $r$ blocks of a stage. Given a subset of rows, the two marginal laws are uniform translates of the same subspace. They coincide or have disjoint supports. A mask reveals the bit exactly when its rows span the first coordinate functional $e_1$. Indeed, if the functional is absent, the row kernel contains a vector whose first entry is one, giving a bijection between the possible inputs with opposite first bits.

\begin{lemma}[Pivot location]\label{lem:rank}
Draw $A$ with independent fair entries and put its $b$ rows in independent uniform random order. Let $T$ be the first number of rows that span $e_1$, with $T=b+1$ if this never occurs. With $1\le k\le b$ columns and integer $a\ge1$,
\[
          \Pr(T\le k-a)\le2^{-a},
          \qquad \Pr(T\ge k+a)\le2^{-a}.
\]
\end{lemma}
\begin{proof}
A nonempty sum of the first $k-a$ rows is uniform on $\F_2^k$. Take the union bound over these sums. For the second event the first $k+a-1$ rows must annihilate some vector with first entry one. Each such vector has probability $2^{-(k+a-1)}$ of this, and there are $2^{k-1}$ vectors. Empty tail events are automatic.
\end{proof}

\begin{proof}[Lower bound of Theorem~\ref{thm:main}]
Let $d=\lfloor c\Dblk\rfloor$ and $r=\lceil(a+4)\log_2 n\rceil$. Take
\[
 b=\lceil 2^{16}d^2 L\rceil,\qquad
 t_j=\frac14+\frac{j}{2(d+1)},\qquad k_j=\lfloor b t_j\rfloor .
\]
Choose $c>0$ small enough depending on $a$ so that $drb\le n$. Pad to length $n$. For large $n$ we have $d\ge2$. Between consecutive centers use the midpoints $s_j=(t_{j-1}+t_j)/2$ for $j\ge2$. The distance from either center is at least $1/(8d)$.

Initially sample independent matrices. For a mask at a separator, the count of visible rows in a given block has law $\Bin(b,s_j)$. Conditional on this count the rows can be taken in uniform order. Let $w=\lfloor b/(32d)\rfloor$. For a block of stage $j$, except with probability at most $2\exp(-2w^2/b)$, the count is at most $k_j-w$. In a block of any earlier stage $i$ it is at least $k_i+w$ with the same guarantee. This follows from Hoeffding's inequality, since the mean is at distance at least $4w-1$ from the relevant dimension. Lemma~\ref{lem:rank} now bounds each of the expectations, over matrices, of $f_j(s_j)$ and $1-f_i(s_j)$ by
\[
                 2\exp(-2w^2/b)+2^{-w}\le e^{-8L}
\]
for sufficiently large $n$. By Markov's inequality and a union bound there is probability $1-o(1)$ that all required quantities are at most $\zeta=e^{-3L}$.

A matrix fails full column rank with probability at most $2^{k_j-b}$ by testing all nonzero input vectors. A row with no nonzero coefficient on the $k_j-1$ nuisance bits has probability $2^{1-k_j}$. Union bounds over all rows and matrices show that we can fix matrices with the required transition estimates, full column rank and fair one-site marginals. Each full block therefore identifies its bit. These properties hold for all hidden vectors at once.

By Lemma~\ref{lem:trans} the prediction table has risk at most $\eL$ at every site and count. Lemma~\ref{lem:sim} proves the claimed depth bound, with a smaller constant to account for rounding.
\end{proof}

For these same public matrices an exact predictor need only answer one question per block. Take rows in any order until $e_1$ is first spanned and hold out the last row of that prefix. Zeros on the preceding rows have positive probability under both hypotheses. The last bit is forced in opposite ways. The separation persists with answers of just three possible types, namely fair, forced zero or forced one. It does not exploit arbitrarily high precision in the exact oracle.

\paragraph{Where the cube root comes from.}
To separate $d$ stages at error $e^{-L}$, a block of order $d^2L$ symbols suffices. Order $\log n$ independent hidden bits per stage defeat polynomial batches of guesses. Multiplying by the $d$ stages gives $n$ of order $d^3 L\log n$. The upper bound matches this accounting even on blocks whose marginals are neither identical nor disjoint on any nonempty proper set.

\section{A sharp depth law for copy and split trees}\label{sec:tree}

We return to the condition $P(x,y)\le 2P(x)P(y)$ from \cite{adaptive}
on each sibling joint law in a balanced binary tree. We give a stronger lower bound
for this condition by determining the exact order of the depth for a
subclass. The argument uses classical results on amplification by
read-once formulas, both for building difficult distributions and for
grouping questions.

\paragraph{A binary tree with a fixed root.}
Each block is generated from its unknown root bit. A copy sends
the incoming bit to both children. A split sends a fresh
fair bit to the left and its exclusive or with the incoming bit to the
right. All fresh bits are independent. Each internal node uses either
operation, possibly differing across a level. The operations are public.
Independent fair padding is permitted. For a fixed mask the two root
laws project to equal or disjoint uniform affine marginals. At a copy
the mask reveals the parent if either child is revealed. At a split it
must reveal both, since a child giving no information about its bit
leaves the other bit fair under either parent.
The events that child masks reveal their respective bits depend only
on disjoint sets of mask indicators. Thus at a common independent
mask rate the reveal probabilities combine by
\[
           A(x,y)=xy\quad\hbox{at a split},\qquad
           C(x,y)=1-(1-x)(1-y)\quad\hbox{at a copy}.
\]
This is an AND/OR tree evaluation \cite{luby}. As a Boolean function
of the mask it reads each leaf indicator once.

\begin{theorem}[Depth of copy and split trees]\label{thm:tree}
Let $\alpha=\log_{\sqrt5-1}2=3.27055\ldots$ and write
\[
  H=L^2+L\log n\log L,\qquad D_*=(n/H)^{1/(1+\alpha)}.
\]
Fix $0<\delta<1/2$, $a\ge1$ and
$100\log n\le L\le n^{1/2-\delta}$.
\begin{enumerate}
\item If $\Rrate\le\eL$, $O_\delta(D_*)$ rounds of width at most $n$
suffice for TV error at most $n^{-3}$.
This holds more generally for binary blocks with the equal-or-disjoint
property of Section~\ref{sec:gate} whose revealing sets are recognized
by monotone read-once AND/OR formulas on their mask indicators.
\item For sufficiently large powers of two $n$ there are complete
binary copy and split trees with expected excess loss at most $\eL$
for every site and count. Samplers of width at most $n^a$ have
worst-case TV error $1-o(1)$ below $c_a D_*$ rounds for some $c_a>0$.
Every pair of sibling intervals in the balanced binary tree on $n$ leaves
has an unconditional joint matrix of rank at most two satisfying
$P(x,y)\le2P(x)P(y)$. All leaves are fair. Every prefix versus suffix
matrix has rank at most $n$.
\end{enumerate}
\end{theorem}

At $L=100\log n$ this gives depth of order
$(n/(\log^2 n\log\log n))^{1/(1+\alpha)}$, with power
$1/(1+\alpha)=0.23416\ldots$ on $n$.
For $L\ge\log n\log L$ the expression simplifies to order
$(n/L^2)^{1/(1+\alpha)}$.
The upper bound uses the structure of the mask event. At the end of
this section we show why the sibling condition alone need not supply
that structure.

\subsection{Separating the stages}

Valiant's amplifier \cite{valiant,dz} exploits an unstable fixed
point of two alternating levels. We need many different transition
centers on trees of the same height. The following interpolation
supplies these while retaining the amplification rate.

\begin{lemma}[Tuning the center on complete trees]\label{lem:tune}
Let $t\in[0.55,0.57]$, let $\Delta>0$ be sufficiently small, and let $L\ge1$.
There exists a complete binary copy and split tree with reveal probability
$f$ satisfying
\[
             f(t-\Delta)\le e^{-3L},\qquad
             1-f(t+\Delta)\le e^{-3L}.
\]
The number of leaves is $O(\Delta^{-\alpha} L^2)$ and can be taken the
same for all such $t$. Every path has a split.
\end{lemma}
\begin{proof}
Put $c=(\sqrt5-1)/2$, $q=1-c=c^2$ and $\lambda=2c$.
Begin with two four-leaf trees with respective curves
\[
        g_0^-(p)=1-(1-p^2)^2,\qquad
        g_0^+(p)=(1-(1-p)^2)^2.
\]
Their values at $t$ bracket $c$ by monotonicity and substitution at
the two endpoints. The width of this bracket is
$2t^2(1-t)^2\le1/8$. Both derivatives exceed one on $[0.54,0.58]$.
Each path in either tree has a split.

Suppose $g_j^-(t),g_j^+(t)$ bracket $p_j$, with $p_j=c$ at even $j$
and $p_j=q$ at odd $j$. Use gate $A$ for even $j$ and $C$ for odd $j$.
Apply the gate to the three pairs $(-,-),(-,+),(+,+)$, always using
disjoint copies. The resulting three values at $t$ are ordered and
bracket $p_{j+1}$. Choose two consecutive values bracketing it to
define $g_{j+1}^-,g_{j+1}^+$. Each consecutive pair changes just one
input. The coefficient of this input is at most $c+w_j$ for bracket
width $w_j=g_j^+(t)-g_j^-(t)$. Thus
\[
           w_{j+1}\le(c+w_j)w_j,\qquad
           w_j\le \rho^j/8,\qquad \rho=c+1/8<1.
\]

Let $J$ be the largest even nonnegative integer with
$\lambda^J\Delta\le1/100$. For both trees at level $j\le J$, each of
the two changes away from the center value at $t\pm\Delta$ has magnitude
at least $z_j$, where
\[
        z_0=\Delta,\qquad
        z_{j+1}=(\lambda-\rho^j/4-z_j)z_j .
\]
Indeed $0<z_j\le\lambda^j\Delta\le 1/100$ by induction.
The base case follows from the derivative bound. Moving both gate inputs
by $z_j$ in the same direction stays in $[0,1]$.
Both partial derivatives at the central pair are at least $c-w_j$,
and the change includes a quadratic term of magnitude $z_j^2$.
Monotonicity therefore gives the asserted induction.
In particular,
\[
  \frac{z_J}{\lambda^J\Delta}
  =\prod_{j<J}\left(1-\frac{\rho^j/4+z_j}{\lambda}\right)
  \ge \exp\left[-\frac2\lambda
          \left(\frac1{4(1-\rho)}+\frac1{100(\lambda-1)}\right)\right]=:K>0,
\]
using $\log(1-u)\ge-2u$ for $0\le u\le1/2$.
Since $\lambda^J\Delta>1/(100\lambda^2)$ and
$w_J\to0$ as $\Delta\to0$, either selected tree has values at
$t-\Delta,t+\Delta$ at most $c-\eta$ and at least $c+\eta$, respectively,
for $\eta=K/(200\lambda^2)$ and all sufficiently small $\Delta$.

Finally, on four independent copies apply
$T(x)=1-(1-x^2)^2$. Its only fixed points in $[0,1]$ are $0,c,1$,
and $T(x)-x$ has the sign of $x-c$ on $(0,1)\setminus\{c\}$.
After a fixed number of such applications both tail errors are at most
$1/8$. A further application sends either error $u$ to at most $4u^2$.
After $k=\lceil\log_2(3L/\log 2)\rceil$ further applications, each
error is at most $2^{-2^k}/4\le e^{-3L}$. All heights were chosen
independently of $t$, and the number of leaves is
$4\cdot 2^J\cdot4^{k+O(1)}=O(\Delta^{-\alpha}L^2)$.
\end{proof}

\begin{proof}[Lower bound of Theorem~\ref{thm:tree}]
Take $r=\lceil 2(a+4)\log_2 n\rceil$ blocks per stage and
$d=\lfloor c_a D_*\rfloor$ stages. Here $d\to\infty$.
Use $\Delta=1/(100d)$ and $t_j=0.55+(2j-1)\Delta$ for $1\le j\le d$.
Let
\[
                 U=\log L+L/r,\qquad
                 m=2^{\lceil\log_2(L/U)\rceil}.
\]
For large $n$, $1\le U\le L$ and $L/U\le m<2L/U$.
At stage $j$ use the tree of Lemma~\ref{lem:tune} with center $t_j$
and error parameter $4U$ in place of $L$. Combine $m$ disjoint copies
with a complete tree of splits. Its reveal probability $f_j$ is the
$m$th power of the original one. Thus
\[
        f_j(t_j-\Delta)\le e^{-12L},\qquad
        1-f_j(t_j+\Delta)\le m e^{-12U}\le e^{-10U}.
\]
The common block size is $b=O(d^\alpha L U)$, a power of two.
Since $rLU=O_a(H)$, we have $drb\le n$ for $c_a$ sufficiently small.
Place the blocks at consecutive aligned nodes of the balanced tree
and pad with independent fair bits.

We modify the test in Section~\ref{sec:gate}. In each earlier stage
require at least $\lceil r/2\rceil$ blocks to be revealing, and require
all revealing blocks to have values compatible with the true choices.
A revealing mask with impossible values fails this condition.
On genuine data only the count of revealing blocks matters.
For a query in stage $j>1$ put $s_j=t_j-\Delta$.
At rates below $s_j$, the probability of being pivotal is at most
$4e^{-12L}$ by the argument of Lemma~\ref{lem:trans}. At rates at
least $s_j$, every earlier block fails to reveal with probability at
most $e^{-10U}$. Independence of masks and a union bound over subsets
give failure probability in one earlier stage at most
\[
                 2^r e^{-5Ur}\le e^{-4L}.
\]
The conversion to fixed counts in Lemma~\ref{lem:trans} gives loss at
most $n(4e^{-12L}+d e^{-4L})\log 2\le e^{-L}$.
In round $j$ of the simulation of Lemma~\ref{lem:sim}, a question
about a later stage must specify at least $\lceil r/2\rceil$ bits
of stage $j$. Which bits it specifies is fixed before that stage's
choices are known. Each such question has probability at most
$2^{-r/2}$ of passing this requirement. The resulting success bound
is $tQ2^{-r/2}+2^{-r}=o(1)$ for $t<d$ and $Q\le n^a$.

Every internal bit is fixed or fair. At a copy the child bits are equal.
At a split they are independent fair bits if the parent is fair, and
are linked by one parity if the parent is fixed. In each case the child
joint matrix has rank at most two and is bounded by twice the product
of its marginals. Applying the independent child channels preserves
both facts. Joins strictly above the blocks are independent, as are
joins in padding. Each path inside a block has a split, giving fair
leaves. In a proper prefix there is at most one partially included
block. The included part of this block decomposes into at most
$\log_2 b$ disjoint full subtrees. Conditional on their root bits,
their interiors are independent of the suffix. Thus the prefix
matrix is a sum of at most $b\le n$ product matrices. A prefix
ending between blocks or in the padding is independent of the suffix.
\end{proof}

\subsection{What a change in the mask rate costs}

We need both the one-sided and two-sided forms of a classical
amplification lower bound. The uniformity in the two input rates
matters because the algorithm chooses them separately at each step.

\begin{lemma}[Amplification cost]\label{lem:ampcost}
Let a monotone read-once AND/OR formula on at most $b$ input
indicators have success probability $f(p)$ for iid inputs of mean $p$.
Take $0<u<v<1$ and let
$q=\min\{1,2v,2(1-u)\}$. Assume $v-u\le q/4$ and
$f(u)\le e^{-L/5}$ for sufficiently large $L$.
Then
\[
 b\left(\frac{v-u}{q^{1-1/\alpha}}\right)^\alpha
 \ \ge\
 \begin{cases}
   c L^2 &\text{if } f(v)\ge 1-e^{-L/5},\\
   c L\log L &\text{if } f(v)\ge 1/2
 \end{cases}
\]
for an absolute $c>0$.
\end{lemma}
\begin{proof}
First consider input rates $a<b'$ in $[1/4,3/4]$. For this paragraph
write $x=f(a), y=f(b')$. We use the bound of Dubiner and Zwick
\cite[Theorem 7.1, Lemma 7.2 and Corollary 7.3(a)]{dz}. It bounds the
size from below by $K_{\rm DZ}(x,y)/K_{\rm DZ}(a,b')$.
Their corollary is phrased at a fixed center, so we detail the
uniform estimates from their underlying potential.
On this compact interval all sufficiently close pairs belong to
their region $A$, where $K_{\rm DZ}$ is a fixed positive multiple of
$|\int_a^{b'} dz/G(z)|^\alpha$ for a continuous positive $G$.
Elsewhere on the compact square the pieces are bounded.
Thus the denominator is $O((b'-a)^\alpha)$ uniformly.
If $x\le e^{-L/10}$ and $y\ge1/4$, the pair lies outside $A$
for large $L$. By symmetry replace $(x,y)$ by $(1-y,1-x)$
if necessary to ensure $x\le 1-y$. The new $x$ is still at most
$e^{-L/10}$ and $y\ge 1/4$. Their global potential gives
\[
   K_{\rm DZ}(x,y)\ge
   \log(1/x)\log\left(\frac{\log(1/x)}{\log(1/y)}\right)
   =\Omega(L\log L).
\]
If also $y\ge1-e^{-L/10}$ before the replacement, it still satisfies
this afterwards. Then $\log(1/y)\le 2e^{-L/10}$ gives $\Omega(L^2)$.
A formula making such a transition cannot be constant, so its two
success probabilities are in $(0,1)$.

For the general input rates randomly keep each leaf with probability
$q$, independently. If $q=2v<1$ set the remaining leaves to zero,
and take $(a,b')=(u/q,v/q)$. If $q=2(1-u)<1$ set the remaining
leaves to one, and take $(a,b')=(1-(1-u)/q,1-(1-v)/q)$.
For $q=1$ use $(a,b')=(u,v)$ without restriction.
In every case $1/4\le a<b'\le3/4$ and $b'-a=(v-u)/q$.
The restricted formula, simplified at constants, has expected size
at most $qb$ counting only variable leaves.
Its success probabilities at $a,b'$ have expectations $f(u),f(v)$
respectively. By Markov's inequality its value at $a$ is at most
$e^{-L/10}$ except with probability $e^{-L/10}$.
If $f(v)\ge 1-e^{-L/5}$ the analogous assertion holds for the failure
probability at $b'$. If $f(v)\ge1/2$, the restricted formula has
success probability at least $1/4$ at $b'$ with probability at least
$1/3$. Thus in either case the required pair of bounds holds with
probability bounded below by an absolute constant. Apply the compact
case on this event and take expectations to get
$qb\ge c(q/(v-u))^\alpha$ times $L^2$ or $L\log L$, as claimed.
\end{proof}

\subsection{A sampler that pays for joint mask events}

\begin{proof}[Upper bound of Theorem~\ref{thm:tree}]
Ignore padding and identical pairs. In each remaining block the full
mask is revealing and the empty mask is not. Let $f_i$ be the reveal
probability of block $i$ and define
\[
        w_i(p)=-\log(1-f_i(p)),\qquad
        s=\lfloor(\log_2 n)/3\rfloor,\qquad
        \varepsilon=e^{-L/4}.
\]
These weights measure the price of conditioning masks to avoid revealing
unknown choices. For independent masks the prices add.

Suppose more than $s$ blocks are unresolved. Choose a common rate
$v$ where the sum of the weights of the unresolved blocks
\emph{after excluding the largest $s$ weights} is $L/4$.
This sum is continuous, zero at zero and tends to infinity at one.
Break ties deterministically. Call the $s$ excluded blocks the first
group. Mark all unresolved blocks $i$ with $f_i(v)\ge\varepsilon$
for resolution in this step. The first group is marked since the
largest remaining weight is at least $L/(4n)$, whereas
$-\log(1-\varepsilon)\le2\varepsilon<L/(4n)$.

For each marked block $i$, let $v_i\le v$ be the first rate with
$f_i(v_i)=\varepsilon$. Some position and some $0<p\le v_i$
have probability at least $\varepsilon/b_i$ of being pivotal under
an iid rate-$p$ mask on the other local sites.
Indeed the sum of pivotal probabilities equals $f_i'(p)$, and
$f_i(v_i)-f_i(0)=\varepsilon$. Draw such a mask conditional on
pivotality. Draw its assignment from the common marginal under both
choices. The two correct answers are opposite point masses.
Draw the exterior at the same $p$ with truthful choices in
resolved blocks. In every unresolved exterior block outside the first
group, condition the mask to be nonrevealing. Sample its assignment
from the common marginal. The total weight of these conditions at
$p$ is at most $L/4$.

Process the first group in increasing order of $v_i$, within one
round. For each question speculate on all assignments of the
preceding first-group choices. Condition the remaining first-group
exterior masks to be nonrevealing as well. Their extra cost is at
most $2s\varepsilon$ since their thresholds are at least $v_i$.
Read replies in this order, using the branch specified by preceding
decisions. Now process all other marked blocks in a second round,
using the first-group choices already obtained. This completes a step.
If at most $s$ unresolved blocks remain, finish them in one round
using the first-group rule alone with $v=1$. The first-group round
uses at most $2^s-1$ queries and the other round at most $n$.

With all preceding choices supplied correctly, each selected question
has density at most
\[
             (b_i/\varepsilon)\exp(L/4+2s\varepsilon)
               \le 2 n e^{L/2}
\]
relative to truthful rate-$p$ data for that position. Choose the point mass closer to the reported conditional,
breaking ties deterministically. An error costs at least $\log 2$.
The truthful expected loss for this position is at most $ne^{-L}$.
Thus the chance of any mistake is at most $2n^3 e^{-L/2}/\log 2$
by coupling to the correct branches up to the first error. A final draw
from the identified product gives the desired TV bound.

It remains to count steps. Call the ordinary steps those beginning
with more than $s$ blocks. After one ordinary step the remaining
weights at its rate sum to at most $2n\varepsilon<L/4$, so the next
ordinary rate is strictly larger. Consider consecutive ordinary
rates $u<v$ and let $S$ consist of the blocks resolved at $v$.
For any subset $T$ of $S$, the event that at least one block in $T$
reveals has a read-once formula obtained by OR on disjoint variables.
Its probability is
\[
               F_T(p)=1-\exp\left(-\sum_{i\in T} w_i(p)\right).
\]
At $u$, $F_T(u)\le n\varepsilon\le e^{-L/5}$.
At $v$, the marked blocks outside the first group alone have
weight at least $L/4-2n\varepsilon\ge L/5$.
Thus $F_S(v)\ge1-e^{-L/5}$.

There are also at least $s$ disjoint subsets $T$ of $S$ with
$F_T(v)\ge1/2$. If the largest weight outside the first group
is at least $\log 2$, take the $s$ singletons of the first group.
Otherwise, greedily gather marked blocks outside the first group
until their combined weight reaches $\log 2$, and repeat on unused
blocks. A completed set weighs less than $2\log 2$.
The available weight $L/5$ exceeds $2s\log 2$.

Let $h=v-u$, $q=\min\{1,2v,2(1-u)\}$ and $B_S=\sum_{i\in S} b_i$.
If $h\le q/4$, apply Lemma~\ref{lem:ampcost} first to $S$, and then
to the disjoint subsets, summing the latter bounds. Taking the maximum
gives
\[
              B_S\ge c H\left(\frac{q^{1-1/\alpha}}{h}\right)^\alpha
\]
after decreasing $c$ by a constant factor.
The intervals are disjoint apart from endpoints, and
\[
         \sum \frac{h}{q^{1-1/\alpha}}
           \le \int_0^1 \min(x,1-x)^{-1+1/\alpha}\,dx<\infty .
\]
Consequently if $k$ intervals satisfy this case, convexity of
$x^{-\alpha}$ gives $n\ge\sum B_S\ge c' H k^{1+\alpha}$.

Finally, intervals with $h>q/4$ either have length greater than $1/4$,
more than double $u$, or more than halve $1-u$.
Every ordinary rate is at least $1/(2n)$, since at that rate the
probability of some revelation is at least $1-e^{-L/4}$ and at
most $nv$. Each ordinary rate $u$ followed by another has
$1-u\ge1/(2n)$, since a remaining block has
$u^{b_i}\le f_i(u)<\varepsilon$.
There are therefore $O(\log n)$ exceptional intervals, allowing one
final jump arbitrarily close to one. This proves
$O(D_*+\log n)=O_\delta(D_*)$ rounds.
\end{proof}

\subsection{Scope of the upper bound}

For affine blocks there is a useful sufficient condition on the
interaction of a subtree with its full exterior.
Represent the coordinates by binary linear forms $a_i$ on independent
fair bits, with the unknown choice imposed by conditioning a linear
form $z$ to equal the chosen bit. Assume that $z$ is in the span of all
the $a_i$ and is nonzero. Write $W_V$ for the span of the forms in
a subtree $V$. If
\[
        \dim\left(W_V\cap(W_{V^c}+\langle z\rangle)\right)\le1
             \quad\text{for every subtree } V ,
\]
then the reveal event is read-once. To see this, start with the request
for $z$ at the root. A request at $V$ is for a nonzero form $w$
in the displayed intersection. Let the child spans be $U_1,U_2$.
If $U_1\cap U_2=0$, the decomposition $w=w_1+w_2$ is unique.
Each nonzero component belongs to its child's displayed intersection.
Thus either pass the request to one child or require both components
by an AND. If $U_1\cap U_2\ne0$, it is a common line and both child
intersections equal this line. Each summand in any decomposition
belongs to it. Hence $w$ is the unique nonzero element of that line.
A sum equal to $w$ must use $w$ in one child and zero in the other.
The request is an OR. At a leaf one tests visibility.

The unconditional sibling bound in Theorem~\ref{thm:tree} is weaker.
For example let $a,b,s$ and all $u_i$ be independent fair bits.
In a single block of sixteen sites use the following two halves,
with addition modulo two,
\[
   (a,b,a+b,u_1,\ a+s,b+s,u_2,u_3),\qquad
   (s+\theta,u_4,u_5,u_6,u_7,u_8,u_9,u_{10}).
\]
At a sibling join the joint rank of the linear forms falls short
of the sum of child ranks by at most one. The three joins with any
loss are the first four leaves, the first eight leaves and the root,
sharing respectively $a+b$, $a+b$ and $s$ up to constants.
The resulting uniform affine joint matrices have density ratio and
matrix rank at most two, since conditioning on the common linear
form makes the two sides independent. All leaves are fair.
There are three independent linear relations in total, so every
prefix versus suffix matrix has rank at most eight.

To learn $\theta$, one must see site 9 and determine $s$ on the left.
The minimal sets on the left that determine $s$ are
$\{1,5\},\{2,6\},\{1,3,6\},\{2,3,5\}$ by direct linear combination.
Thus $\{1,3,6,9\}$ is a minimal set forcing revelation, while
$\{1,3,6\}$ is a minimal set whose absence prevents revelation.
These two certificates intersect in three variables.
For a monotone read-once formula any minimal one-certificate and
minimal zero-certificate intersect in exactly one variable. This
is the necessary direction of Gurvich's criterion \cite{gurvich}. It
follows by induction since at an AND the former uses both children
and the latter just one, with the roles reversed at an OR.
Hence the sibling condition does not imply the hypothesis used in the
upper bound. The optimal exponent for all factor-two sibling laws
remains open.

\section{What changes if the training masks change?}\label{sec:objective}

The lower bounds permit tiny error at every count and even at every target site. Changing only the probabilities of those counts cannot exclude these examples. We now change \emph{which} sites are likely to be visible together. The change has a direct quantitative interpretation as a loss condition.

\paragraph{Isolated blocks.}
Choose a uniform target $i$, and let its block have size $b$. Hide everything outside that block. Inside, use an independent common reveal rate drawn uniformly on $[0,1]$ for the $b-1$ other positions. Equivalently the visible count within this block is uniform on $0,\ldots,b-1$ and the subset is uniform conditional on that count. Denote the resulting expected excess log loss by $\mathcal R_{\rm local}$. This design uses the public partition and requires no knowledge of the correct choices.

\begin{theorem}[One round with optimal loss dependence]\label{thm:local}
For arbitrary pairs of candidate laws there is a sampler making at most one query per block in a single round with
\[
                  \TV(P_\theta,Q)\le4\sqrt{n\mathcal R_{\rm local}} .
\]
For any $R>0$, every algorithm, with any number of queries, has worst-case TV error at least $\min(1/4,\sqrt{nR}/2)$ under $\mathcal R_{\rm local}\le R$.
\end{theorem}

A sequential sampler can attain the same rate up to constants by using independent random orders inside the blocks. It uses $n$ questions and as many rounds as the length of the largest block. The one-round construction uses the candidate laws to decide which single conditional to test. It does not need to identify a bit reliably if getting that bit wrong has little effect on the output law.

\subsection{How to choose one question}
Put $H^2(P,Q)=\sum_x(\sqrt{P(x)}-\sqrt{Q(x)})^2$. In this convention
$\TV(P,Q)\le H(P,Q)$ and $H^2(P,Q)\le\KL(P\|Q)$. The first follows from Cauchy--Schwarz and the second by applying $-\log z\ge1-z$ to the square-root probability ratio.

Fix one block, with alternatives $P_0,P_1$. For a permutation of its positions and step $t$, write $z$ for the prefix of length $t-1$ in this order. Let $a_h=P_h(z)$ and $u_h$ be the next conditional law given that prefix. Use the weight
\[
             w(t,z)=\min(a_0,a_1)\,H^2(u_0,u_1)
\]
with zero weight on prefixes impossible under either hypothesis. Let $Z$ be the sum of these weights over $t,z$, averaged over a uniform permutation. Each permutation is included with its uniform mass \emph{before} normalizing all weights by the common $Z$.

\begin{lemma}[Common mass and separation]\label{lem:H}
For any two laws, $Z\ge H^2(P_0,P_1)/4$.
\end{lemma}
\begin{proof}
Fix an order. Give the bit a fair prior for this proof alone. Let $\pi$ be the posterior probability of bit zero after observing a prefix. Its process is a bounded martingale. At a common prefix $\pi=a_0/(a_0+a_1)$. If the next token is drawn from the mixture $m=\pi u_0+(1-\pi)u_1$, the conditional second moment of the change in the posterior is
\[
   \pi^2(1-\pi)^2\sum_{x:m(x)>0}
                   \frac{(u_0(x)-u_1(x))^2}{m(x)}
        \le \pi(1-\pi)H^2(u_0,u_1).
\]
Indeed $(\sqrt{u_0(x)}+\sqrt{u_1(x)})^2\le m(x)/(\pi(1-\pi))$ by Cauchy--Schwarz. If the prefix is possible under only one hypothesis the posterior cannot change. Multiply by prefix probability $(a_0+a_1)/2$. The coefficient of the squared Hellinger distance becomes $a_0a_1/(2(a_0+a_1))\le\min(a_0,a_1)/2$.

Sum over steps and prefixes. Orthogonality of martingale increments makes the left side the variance of the final posterior, namely
\[
   \frac18\sum_{x:P_0(x)+P_1(x)>0}
        \frac{(P_0(x)-P_1(x))^2}{P_0(x)+P_1(x)}
               \ge\frac18 H^2(P_0,P_1).
\]
The right side is at most half the weight sum. Average over the permutation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
For distinct alternatives use the normalized weights to choose a single order, step and context. Ask for the conditional at that step without revealing any outside values. Choose the candidate with conditional law closer to the reported vector in Hellinger distance, breaking ties deterministically. Skip identical pairs.

Let $e_j$ be the probability of an incorrect choice in block $j$ of length $b$, and $R_j$ its local risk conditional on the target site belonging to that block. On every incorrect decision the true conditional has KL to the answer at least $H^2(u_0,u_1)/4$ by the triangle inequality and the preceding comparison with KL. Multiply by the smaller prefix mass, sum over steps and assignments and average over orders. That smaller mass is bounded by the true one. A uniform step in a random permutation has exactly the local test law when the prefix values come from the truth. Thus
\[
            e_j Z\le 4bR_j,\qquad
            e_j H^2(P_0,P_1)\le16 b R_j .
\]
Use fresh independent draws from the chosen laws. The squared Hellinger distance between products is at most the sum for their factors, since the affinities $1-H^2/2$ multiply. By convexity in the second argument, the output mixture therefore obeys
\[
             H^2(P_\theta,Q)\le16\sum_j b_j R_j
                                        =16 n\mathcal R_{\rm local}.
\]
This proves the upper bound.

For the lower bound take one block of $n$ bits. All bits are independent and fair except the first, with probability $1/2\pm z$ of one. Report a fair prediction on every question. Under either hypothesis the risk is at most $4z^2/n$, since KL is bounded by chi-square. The two full laws have TV distance $2z$ and the answers are identical. Take $z=\min(1/4,\sqrt{nR}/2)$ and apply the triangle inequality.
\end{proof}

\subsection{A finite implementation for autoregressive candidates}\label{sec:runtime}
Neither the posterior-variance argument nor the local loss bound requires uniform permutations. Choose any known distribution on orders within each block, even a single fixed order, and evaluate the local objective at a uniform step of that order. Give the probe weights the same order distribution. The proof of Theorem~\ref{thm:local} is unchanged. In particular a left-to-right training objective within each block can use left-to-right candidate models. Questions reveal the corresponding prefix and hide every other block.

The exact normalization of the probes need not be computed. Suppose we can draw and score prefixes and compute the next-token distribution under both candidates in the chosen order. Independently propose an order, a uniform step and a visible prefix from the equal mixture of the candidates. Accept that proposal with probability
\[
                  \frac{\min(a_0,a_1)H^2(u_0,u_1)}{a_0+a_1}.
\]
This probability is at most one. Since the proposed prefix has mass $(a_0+a_1)/2$, the acceptance probability averaged over proposals is $Z/(2b)$. Conditional on acceptance the question has exactly the required distribution.

Try at most $T$ local proposals per block and choose candidate zero on a shortage. Only an accepted proposal is sent to the predictor. Every block can prepare its question before the common batch. With $x=H^2(P_0,P_1)$ the extra contribution to squared Hellinger loss from a shortage is at most
\[
 x(1-Z/(2b))^T\le x\exp(-Tx/(8b))\le8b/(eT).
\]
Consequently the implemented sampler satisfies
\[
             \TV(P_\theta,Q)^2\le16n\mathcal R_{\rm local}
                                      +\frac{8n}{eT}.
\]
Thus $O(n/\epsilon^2)$ trials per block suffice to add at most $\epsilon^2$ to this squared-error bound. These trials involve only the public models. They can be expensive or sequential in their own right. One round counts only queries to the unknown predictor.

\paragraph{Pivotal questions.}
In the binary equal-or-disjoint examples the rule above has a simpler form. Along any local permutation there is exactly one pivotal position. Sample the preceding values from their common law and ask about that position. The two possible predictions are opposite point masses. The expected loss of this probe is at most $b_jR_j$ since it is one nonnegative term in the expected loss sum over the permutation. A wrong decision requires loss at least $\log 2$. Thus the TV error is at most $n\mathcal R_{\rm local}/\log 2$.
\paragraph{Mixing objectives.}
If a fraction $\omega>0$ of training questions use the local law and the rest follow any other schedule, divide a bound on the mixture excess by $\omega$ to bound the local risk. For instance with $\omega=1/n$ and total excess at most $n^{-100}$, Theorem~\ref{thm:local} gives one round with vanishing error for all pairs. Theorem~\ref{thm:main} requires order $(n/\log^2 n)^{1/3}$ rounds in the worst case even at that accuracy at \emph{every} exchangeable mask size. The same partition, public candidates and queries are permitted in each problem. This comparison is about population guarantees. It presupposes that the required accuracy is reached. It does not bound the number of training records, optimization cost or achievable neural approximation error.

\paragraph{A constant margin in a targeted experiment.}
For the disjoint blocks, instead evaluate the pivotal question itself in every block. If its expected excess is at most $\log 2-\xi$ in each block for some $\xi>0$, Jensen's inequality implies expected predicted mass at least $e^\xi/2$ on the correct conditional support. The signed difference of the two support masses has mean at least $e^\xi-1$ in the correct direction. Averaging $O(\xi^{-2}\log(n/\epsilon))$ independent probes in parallel per block suffices by Hoeffding's inequality. At equality with $\xi=0$ a predictor using the equal-mixture conditionals in each binary block costs exactly $\log 2$ at every pivot and reveals none of the choices. Disjoint full supports then give worst-case TV at least $1-2^{-M}$ for any algorithm by averaging over $\theta$.

\subsection{Coherent predictions at common reveal rates}\label{sec:coherent}

Say a table is \emph{coherent} if it agrees with one law $Q$ on every
conditioning event of positive $Q$ mass. The sampler is not given $Q$,
which need not be a product.

\begin{proposition}[Coherence removes the depth obstruction]\label{prop:coh}
For a coherent table with a product target and two public candidates
per block, let $D$ be a known upper bound on $n\Rrate$. A single
batch of at most one question per block achieves TV error at most
\[
 \min\{1,\ 4\sqrt{MD},\ 4\sqrt D+8M D^{2/3}\}.
\]
For $\Rrate\le\eL$ in Theorem~\ref{thm:main}, the minimax TV error
with this budget is $\Theta(\sqrt{n\eL})$.
\end{proposition}
\begin{proof}
Finite $\Rrate$ implies every word of positive target mass has
positive $Q$ mass. Otherwise its first zero-probability prefix
along a fixed order forces infinite loss after the preceding prefix,
on a mask of positive probability at every interior rate.

Integrating a common reveal rate uniformly over $[0,1]$ gives the
preceding set of a uniform target in a uniform permutation: a
particular set of size $s$ has probability $s!(n-1-s)!/n!$.
Summing conditional excesses along each order gives
\[
 \KL(P_\theta\|Q)=n\int_0^1\E_{i,S\sim p,X}\ell_i(S,X_S)\,\dd p\le D.
\]
Inside a block $b_jR_j=\KL(P_{j,\theta_j}\|Q_{B_j})\le D$
by the same identity and marginalization. Summing and applying
Theorem~\ref{thm:local} gives $4\sqrt{MD}$. This yields the bound
$4n e^{-L/2}$ suggested in the review. The sum of marginal KL
divergences need not be bounded by joint KL since $Q$ may be dependent.

To avoid this multiplicity cost write $x_j=H^2(P_{j,0},P_{j,1})$
and call a block weak if $x_j\le4D^{2/3}$. Skip identical pairs.
For a nonweak block use its isolated probe. Its error probability
$e_j$ satisfies $e_j x_j\le16D$ by the proof of Theorem~\ref{thm:local}.
Replacing its output by the true block law costs at most
$e_j\sqrt{x_j}\le8D^{2/3}$ in TV. Make these replacements jointly
by coupling fresh product draws conditional on the decisions.

Order the weak blocks arbitrarily. Draw a single auxiliary word on them
using the product of their candidate-zero laws. At each weak block's
interior probe also reveal all earlier weak blocks of this word.
All other exterior positions remain masked. Prepare the word and all
interior probes before reading any answer.

First analyze the probes using the true product in place of the
auxiliary law. Given a supported exterior prefix the true law of the
current block is unchanged. The same weighted-probe argument bounds
$x_j$ times conditional decision error by 16 times the conditional
KL of that block to its $Q$ law given this prefix. Averaging and
summing, the chain rule on the weak marginal charges at most $16D$
in total. Thus the weak output has TV error at most $4\sqrt D$ by
product Hellinger subadditivity and mixing. Decisions need not be
independent.

Let $T$ sum the $x_j$ over the weak blocks. Coupling the two auxiliary
words maximally costs probability at most $\min(1,\sqrt T)$. When
they agree the weak decisions can agree. Even when they differ,
the two product output laws given the decisions have TV at most
$\min(1,\sqrt T)$. Couple the fresh outputs afterwards. The resulting
cost is at most $T$, hence at most $4D^{2/3}$ per weak block. This
also handles auxiliary words impossible under the true law. Add the
two groups' costs. The choice of algorithm uses $D,M$ alone.

With $D=n\eL$ in the stated range, $M D^{1/6}=o(1)$.
The fair table from the lower bound of Theorem~\ref{thm:local} is coherent
and has the same risk at each common rate. It gives a matching lower
bound $\sqrt D/2$ for small $D$, even with unlimited queries.
\end{proof}

\paragraph{What the lower bound requires of an inconsistent table.}
Assume finite common-rate risk. Let $\Gamma$ bound the absolute
value of
\[
 \E_{X\sim P_\theta}\log
 \frac{q_i(X_i\mid X_S)\,q_j(X_j\mid X_S,X_i)}
      {q_j(X_j\mid X_S)\,q_i(X_i\mid X_S,X_j)}
\]
for all distinct $i,j$ outside $S$. These logarithms exist on the
support. Swapping two adjacent positions changes an order's total
expected excess by at most $\Gamma$. True chain terms cancel, and
all later contexts agree. This is a loss version of the question of
order consistency \cite{swap,coding}. It need not certify
distributional consistency.

Move block $j$ to the front of a uniform permutation preserving
both relative orders. The expected number of adjacent swaps is
$b_j(n-b_j)/2$. The initial total expected excess is at most
$D=n\Rrate$ even for an inconsistent table. Afterwards the first
part contributes $b_jR_j$ and the rest is nonnegative. Thus
Theorem~\ref{thm:local} gives
\[
 \TV(P_\theta,\widehat P)^2\le
 16\left(MD+\frac{\Gamma}{2}\bigl(n^2-\sum_j b_j^2\bigr)\right).
\]
Any family defeating this sampler by a constant in the range of
Theorem~\ref{thm:main} must therefore have $\Gamma=\Omega(n^{-2})$
on some instances. Inconsistency alone need not cause difficulty.

\paragraph{Dependence between blocks.}
Suppose that $P$ has each block marginal among its public candidates
but need not be a product. The first coherent argument still
estimates the product of these marginals by marginalizing $\KL(P\|Q)$
for each block. TV error to $P$ is then at most
\[
 4\sqrt{Mn\Rrate}+\TV\left(P,\bigotimes_j P_{B_j}\right)
 \le 4\sqrt{Mn\Rrate}+
 \sqrt{\tfrac12\KL\left(P\middle\|\bigotimes_j P_{B_j}\right)}.
\]
Thus small total dependence suffices at the indicated accuracy.
Low-order independence or vanishing dependence per site has a
different implication.

\begin{proposition}[Local independence can coexist with large depth]
For $n=m^2$ there exist full-support binary laws with every set of at
most $m-1$ coordinates uniform and independent and total correlation
per coordinate at most $(\log 2)/m$, such that exact coherent masked
access can require $\Omega((m/\log m)^{1/3})$ rounds at TV error
$1/4$ and polynomial width. Here only singleton marginals are
prescribed. The dependence law is unknown.
\end{proposition}
\begin{proof}
Fix the polynomial width exponent. We use the hard distribution in
the proof of \cite[Section~5, Theorem~33]{anari}.
The nonempty promise follows from that proof. For any fixed polynomial
counting width, its distributional bound on success below the stated
round threshold is $o(1)$. On the other hand, taking zero pins in
Lemma~35 there gives probability at most $2^{-a_i}$ of an empty
solution set in block $i$, where $a_i$ is its dimension parameter.
Thus the whole solution set is nonempty with probability
$1-o(1)$ by a union bound. Conditioning the success bound on this
event still gives $o(1)$. A simulator receiving a zero total count
can simply report failure.
Take the uniform law on the resulting nonempty solution set and mix
it with weight $1/4$ of the uniform law on all $m$ bits. For each sampled bit independently draw a uniform
string of length $m$ conditional on its parity being that bit.
Any proper subset in each string is uniform regardless of parity.
Conditional entropy given all parities equals $m(m-1)\log 2$,
giving the total-correlation bound. The uniform component gives
full support.

A partial assignment pins original bits only in fully observed
strings. Its probability is the mixed-law probability of those pins
times $2^{-(m-1)}$ per full string and $2^{-s}$ per partly observed
string with $s$ specified bits. Thus each single-site conditional
is obtained with a constant number of parallel counting queries,
including the count of all solutions for normalization. The width
is polynomial in $m$. An output within the claimed TV distance
gives a solution by taking parities with probability at least
$3/4-1/4=1/2$, contradicting the cited bound below the stated depth.
This reduction uses unknown dependence and gives no lower bound
for a specified known dependence mechanism.
\end{proof}

\section{How the number of candidates changes the depth}\label{sec:multi}

For this section a block may have up to $m$ public laws and one
unknown correct choice. We allow $2\le m\le n$ and polynomial
query width. No ordering of the alternatives is given. The binary
case in Theorem~\ref{thm:main} has the additional advantage of a
linear total query upper bound.

\begin{theorem}[Many alternatives]\label{cor:multi}
Under either common-rate or fixed-count risk at most $\eL$, in the
range of Theorem~\ref{thm:main}, the worst-case depth at fixed
TV error in $(0,1)$ has order
\[
              \left(\frac{n\log m}{L\log n}\right)^{1/3}.
\]
The upper bound uses width at most $n^3$ and gives TV error
at most $n^{-3}$. The lower bound holds for each fixed polynomial
width exponent with a corresponding constant, even with binary
sites, fair one-site marginals and the loss guarantee separately at
each site and visible count. Under local masks a single batch of
$O(Mm^2\log m)$ questions gives TV error
$O(\sqrt{n\mathcal R_{\rm local}})$ with an absolute constant.
\end{theorem}

\subsection{A tree of public partitions}
Write $\tau=n^{-10}$. In a given block put an edge between candidates
$i,j$ at reveal rate $p$ if
$F_{ij}(p)=\E_{S\sim p}\TV(P_{i,S},P_{j,S})\le\tau$.
This is a pseudometric since the mask distribution is common.
It is nondecreasing by thinning and marginalization. The connected
components therefore refine as $p$ increases. At any rate a component
has diameter at most $(m-1)\tau$. The graph begins connected.
Every pair with $F_{ij}(1)>\tau$ crosses $\tau$ at a unique
$p_{ij}\in(0,1)$ by continuity, monotonicity and the polynomial
formula for a finite mask.

Delete all edges with the same threshold together just after their
threshold. Record only actual component splits. If a parent splits
at $p$ then before splitting it has diameter at most $(m-1)\tau$
at $p$ itself. Every pair in distinct children has threshold at most
$p$. Components may still contain alternatives whose own threshold
has passed. The path bound on their distance still applies.

To resolve a split compare every pair in distinct children with
Lemma~\ref{lem:probe}. Its interior rate $u$ is below the pair
threshold and hence at most $p$. A candidate loses if it loses
any of these comparisons. As long as all comparisons involving the
true candidate are correct, it is undefeated and every candidate
outside its child loses. Take the child containing an undefeated
candidate, using fixed tie breaking or a default on failure. Keep
the whole child for later splits. The path of correct children is
fixed by the true label regardless of replies between false labels.

\paragraph{One grid for all splits.}
Put $B=(n^2 L(\log m)^2/\log^2 n)^{1/3}$. Sort all recorded split
times across all blocks. Group them by \eqref{eq:grid} with this $B$
and $\lambda=L/(8B)$. The probe and grid proofs apply with our
smaller $\tau$. In fact $p_{ij}\ge\tau/n=n^{-11}$ since
$F_{ij}(p)\le bp$, and $\lambda=o(1)$ uniformly. Thus there are
$O(\log n+\sqrt{B/L})$ intervals. Each interval begins at its
first actual split time $p_0$. Use the following two steps.
\begin{enumerate}
\item In one batch test all scheduled splits of blocks of size
at most $B$ throughout this interval, including descendant splits.
Use $v=\min(u,p_0)$ for the exterior. In each exterior block use
a fixed representative of its component at the start of the
interval. For a correct starting state its visible marginal is
within $(m-1)\tau$ in expected TV of the true marginal at $v$.
The same calculation as in \eqref{eq:budget} applies since
$u$ is at most the upper end of the interval. Traverse the
resulting decisions only along the selected paths.
\item Resolve the splits of larger blocks in this interval by
increasing split time with arbitrary fixed tie breaking. Always
take the next split in the current components. Use $v=u$ for
each pair. Small blocks have finished the interval, and every
other large block is in a component whose next split is no earlier
than the present time, or has no split left. Thus the same path
diameter bound applies to each exterior representative. Ties are
harmless since edges persist at equality.
\end{enumerate}

\paragraph{Parallel speculation with a variable number of children.}
The second step is a decision tree with a public transition to
each child. Give a split from a parent of size $k$ to a child of
size $j$ weight $j/k$. The outgoing weights sum to one. These are
bookkeeping weights, unrelated to any prior on the unknown labels.
From the start of a batch, submit every test at nodes whose incoming
product of weights is at least $n^{-1/2}$, stopping a branch when the
interval ends or the product first falls below $n^{-1/2}$. Include the
comparison that causes the crossing. Histories querying one fixed unordered pair in one
block form an antichain since no split below that comparison
can separate the same pair. Their incoming masses sum to at
most one, so at most $\sqrt n$ such histories are queried.
A large-block batch thus uses at most
$\sqrt n(n/B)\binom{m}{2}\le n^3$ requests for large $n$, since
$B\ge c n^{2/3}/(\log n)^{1/3}>\sqrt n$. The small-block step
uses at most $M\binom{m}{2}$ requests. Randomness for each possible history can be prepared in advance.
After reading the replies, follow the selected path.

Each batch ending by mass decrease uses more than $(\log n)/2$ of
negative log weight. Along any path over all intervals these costs
telescope separately for each large block, each contributing at
most $\log m$. Thus there are at most $2n\log m/(B\log n)$ such
batches, plus at most one unfinished batch per interval. Including
the steps for small blocks yields the claimed order, since the
power term dominates $\log n$ when $L\le n^{1-\delta}$.

\paragraph{Accuracy.}
Couple the computation to the deterministic path of true components
until the first wrong comparison against a true candidate. On that
path the exterior substitution costs at most $nm\tau$ per comparison.
The probe gap is now at least $n^{-11}/2$, so
$\sqrt{2n}\,\gamma^{-2}e^{-7L/16}\le n^{-20}$ still holds for
large $n$. A pair separates at most once, hence $Mm^2$ bounds the
number of relevant comparisons. The union bound costs at most
$n^3(n^{-20}+nm\tau)$. At the end draw independently from any
representative per remaining component at additional cost at most
$nm\tau$. The sum is below $n^{-3}$. Off-path questions can be
ignored, including all answers on null contexts.

\subsection{A binary lower bound with several choices per matrix}
Fix a width bound $n^a$ with $a\ge1$. Let
\[
 h=\lfloor\log_2 m\rfloor,\quad
 r=\lceil(a+4)\log_2 n/h\rceil,\quad
 d=\left\lfloor c\left(\frac{n\log m}{L\log n}\right)^{1/3}\right\rfloor.
\]
Use $b=\lceil 2^{16}d^2 L\rceil$ and the same centers $t_j$,
dimensions $k_j$, midpoints $s_j$ and width
$w=\lfloor b/(32d)\rfloor$ as in Section~\ref{sec:dense}.
Choose $c>0$ sufficiently small depending on $a$ so that $drb\le n$,
and pad with fair sites. Uniformly in $m$, $d$ tends to infinity,
$w\gg h$, and $k_j>h$. In a single length-$b$ binary block in
stage $j$ use
\[
        A_j(\theta,U)^{\mathsf T},\qquad
        \theta\in\{0,1\}^{h},\qquad
        U\sim\Unif(\{0,1\}^{k_j-h}).
\]
There are $2^h\le m$ public candidates. Hidden vectors are separate
in each of the $r$ blocks per stage and each block draws fresh $U$.

Let $E$ be the $h$-dimensional subspace on the first $h$ coordinates
in the ambient vector space $\F_2^{k_j}$. If the span of
a visible subset of rows meets $E$ only at zero, its visible law
does not depend on the label. Indeed no linear functional of those
observations cancels the nuisance coordinates while retaining a
nonzero label coefficient, so the label-induced translations belong
to the image of the nuisance columns. Full column rank of the visible
rows, on the other hand, determines the label and the nuisance vector.
Intermediate masks can disclose some of the label. We need no
equal-or-disjoint dichotomy for the entire family.

For $t\le k_j-w$ independent fair rows, intersection with
$E\setminus\{0\}$ has probability at most $2^{t+h-k_j}\le2^{h-w}$
by a union bound over nonempty row sums. For $t\ge k_j+w$, failure
of full column rank has probability at most $2^{k_j-t}\le2^{-w}$
by testing nonzero column vectors. The same binomial tails used in
Section~\ref{sec:dense} and $w\gg h$ imply that the expected
probability at $s_j$ of any disclosure in stage $j$, or of failure
of full rank in any particular earlier block, is at most $e^{-8L}$
for large $n$. By Markov's inequality and a union bound, fix matrices
for which every such probability is at most $\zeta=e^{-3L}$,
all matrices have full column rank, and every row has a nonzero
nuisance part. The last two conditions fail with probability at most
$\sum_j(2^{k_j-b}+b2^{h-k_j})=o(1)$ over the matrices.
Thus every site is fair under every label, and a complete block
determines its label.

Default to the conditional of the uniform mixture over labels in
the queried block, with a fair answer off mixture support. Only
when every earlier block has visible full column rank with values
compatible with its true label, use the true local conditional if
defined. Otherwise retain the default, including at incompatible
current contexts. These rules specify a fixed table. On true
contexts a default answer incurs at most $\log 2$ loss. Under the
mixture the next bit is either fair or fixed by the linear
observations, in which case the true answer is identical. If the
augmented visible span reveals no label functional the default is
exact as well. At $p\le s_j$ the probability of disclosure upon
adding the queried site is at most $4\zeta$ by conditioning that site
present at $s_j$. At $p\ge s_j$ the chance of failure in any earlier
block is at most $dr\zeta$. The first stage is always answered
correctly on true data. As in Lemma~\ref{lem:trans}, converting to
each fixed count costs at most a factor $n$, giving loss at most
$\eL$ for every site and count.

In the progressive simulation of Lemma~\ref{lem:sim}, an answer
about any stage later than $j$ can differ from default only if its
context specifies and matches every earlier stage-$j$ label,
a vector of $rh$ fair bits. A fixed output is compatible with at
most one final-stage vector. Thus the success bound becomes
$(1+t n^a)2^{-rh}=o(1)$ for $t<d$. The lower bound follows by
testing membership in target support.

\subsection{Local masks need no multiplicative loss penalty in the number of alternatives}
Repeat each distinct pair's local probe independently $2k+1$ times,
where $k=\lceil\log_2 m\rceil$, and take the majority winner.
All questions may be prepared together. For a true candidate versus
an opponent at squared Hellinger distance $x>0$, a single probe
errs with probability at most $16D_j/x$, $D_j=b_jR_j$.
If $x\ge128D_j$, the majority error probability is bounded by
\[
 2^{2k+1}(16D_j/x)^{k+1}
 \le 32(D_j/x)2^{-k}.
\]
Give each candidate a score equal to the largest squared Hellinger
distance to any opponent beating it, zero if none. Select a
minimum-score candidate as in \cite{tournament}. Its squared
distance to the true candidate is bounded by the true score:
the direct comparison charges one of the two scores. Identical
laws can first be collapsed. The true score has expectation at
most $128D_j$ plus the sum over distant opponents of $x$ times
their win probability, in total at most $160D_j$. Mixing over
decisions and using product subadditivity gives
$\TV^2\le160n\mathcal R_{\rm local}$. The binary lower bound
of Theorem~\ref{thm:local} applies to this class too. Extra probes
remove the loss factor at polynomial width. This argument does
not optimize the number of probes.
\hfill$\square$

\section{Finite examples and numerical checks}\label{sec:evidence}

We use synthetic distributions and specified predictors. The numerical work separates exact calculations, simulations of actual words and upper bounds for lengths too large for a direct simulation. None of the predictors was fitted to data.

\subsection{How much error is required to hide a bit?}
A finite calculation for \eqref{eq:lin} gives smaller constants than the asymptotic proof. Let $D_m$ be the mean excess loss in \emph{bits} for a uniform visible set of size $m$ followed by a uniformly chosen hidden target. Then $S=\sum_{m=0}^{n-1}D_m$ is the expected number of withheld pivotal answers along a uniform permutation. It upper bounds the worst count's site-averaged error in bits. Each withheld answer requires the block's pivotal row to precede the pivotal row of at least one earlier-stage block. A missing pivot has global time infinity. Hence $S$ is bounded by the expected number of inversions of these rows across stages.

\begin{proposition}[Finite bound for the dense family]\label{prop:bridge}
Consider $d\ge2$ independent stage matrices with iid fair entries, without rank conditioning, strictly increasing dimensions $1\le k_j\le b$, and $r$ copies per stage. For $b\ge5$ put
\[
 g=\min_j(k_{j+1}-k_j),\quad v=\min(g+1,\lfloor(b-2)/3\rfloor),
 \quad \lambda=\frac{b+v+1}{b-v}.
\]
Then $1<\lambda<2$ and the average over stage matrices satisfies
\[
 \E S\le B_*:=\binom d2 r^2
       \frac{\binom{2b}{b+v}}{\binom{2b}b}\,(2-\lambda)^{-2}.
\]
\end{proposition}
\begin{proof}
A pair of blocks at stages $i<j$ has independent local pivotal times $T_i,T_j$ as in Lemma~\ref{lem:rank}. By summing the geometric tails,
$\E\lambda^{\pm(T_i-k_i)}\le1+(\lambda-1)/(2-\lambda)=(2-\lambda)^{-1}$,
and similarly for $j$. Their interleaving in the permutation is independent of those times. The count of stage-$j$ rows minus stage-$i$ rows forms a uniform bridge from zero to zero with $b$ steps of each sign. Inversion requires the bridge to reach $T_j-T_i+1$ or higher. For an integer $a\ge0$ the probability of reaching $a$ is
$R(a)=\binom{2b}{b+a}/\binom{2b}b$ by reflecting the path after its first visit to $a$. Extend $R$ by one below zero. The ratios at consecutive nonzero entries are nonincreasing and $R(v+1)/R(v)=1/\lambda$. Thus $R(a)\le R(v)\lambda^{v-a}$ for every integer $a$. Take expectations, use $v\le k_j-k_i+1$, and sum over pairs. This argument permits sharing the matrix within a stage.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Analytical bounds for the dense family with 128 blocks per stage. Each row holds for a random public matrix draw with probability at least $0.99$, simultaneously over every hidden vector. Values are rounded upward.}\label{tab:dense}
\medskip
\begin{tabular}{rrrr}
\toprule
Stages & Block length & Total length & Upper bound on $S$ (bits)\\
\midrule
3 & 512 & 196,608 & $2.637\cdot10^{-7}$\\
4 & 2,304 & 1,179,648 & $2.388\cdot10^{-21}$\\
8 & 12,544 & 12,845,056 & $8.545\cdot10^{-21}$\\
16 & 57,600 & 117,964,800 & $3.399\cdot10^{-20}$\\
32 & 246,016 & 1,007,681,536 & $1.359\cdot10^{-19}$\\
\bottomrule
\end{tabular}
\end{table}

In Table~\ref{tab:dense} the dimensions are evenly spaced from $b/4$ to $3b/4$. We used $101B_*$ and Markov's inequality. The rank failure probability is at most $\sum_j2^{k_j-b}\le d\,2^{-b/4}<10^{-6}$ in the listed cases. For any full-rank draw Lemma~\ref{lem:sim} holds independently of the averaging argument. For example at eight stages even seven rounds of $10^{12}$ queries each have average probability at most $(1+7\cdot10^{12})2^{-128}$ of returning a supported word, while an exact oracle needs at most 1,024 queries in one round.

As a small independent check we used $b=4$, two blocks of dimensions two and three, and all matrix draws including deficient ones. Counting 73,400,320 matrix-pair and interleaving cases grouped by local pivot times gave $S$ averaged over matrices equal to $27143577/73400320$ bits. A separate rank recursion with hypergeometric interleavings agreed at every count. The large-length bounds use integer binomial coefficients and rational inequalities, without simulating complete words at those lengths.

\subsection{Direct generation with 1,024 sites}
We illustrate the earlier all-block rule of Section~\ref{sec:gate} on copy and split trees. The sharper construction in Section~\ref{sec:tree} uses different level sequences and a partial disclosure test. Here we simulated the original illustration at $d=r=4$, $h=6$. For the four centers equally spaced between $0.3$ and $0.7$, the level sequences in order from the leaves to the root are
$\mathrm{CAC CAC}$, $\mathrm{CAC AAC}$, $\mathrm{ACA CCA}$ and $\mathrm{ACA ACA}$, with $A$ denoting a split. Each trial draws independent fair choices for the 16 roots and fixes them. The predictor propagates sets of possible roots from a partial assignment. The default is the conditional with a fair prior on the local root. The checks for smaller trees included 274,168 local probability comparisons and 32,768 two-block comparisons with full enumeration.

For iid masks the pivotal probability of a given target in stage $j$ is $f'_j(p)/2^h$ by symmetry and the derivative identity in Lemma~\ref{lem:probe}. The chance of withholding its answer is
\[
                 \frac{f'_j(p)}{2^h}
                   \left(1-\prod_{i<j} f_i(p)^r\right).
\]
Figure~\ref{fig:curves} plots these quantities. At fixed counts we convolved integer counts of masks by the number of visible sites. Averaged over all positions and then uniformly over counts the withholding probability was $0.003776$. Its maximum over counts was $0.010859$ at 509 visible sites. Multiplication by $\log 2$ gives excess loss in nats.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,x=1cm,y=1cm]
\begin{scope}[shift={(0,0)}]
\node[anchor=west,text=navy] at (-.24,3.94) {\bfseries Block bit revealed};
\draw[gray!27] (0,0) -- (5.95,0);
\node[anchor=east] at (0,0) {0};
\node[anchor=north] at (0,0) {0};
\draw[gray!27] (0,0.85) -- (5.95,0.85);
\node[anchor=east] at (0,0.85) {0.25};
\node[anchor=north] at (1.4875,0) {0.25};
\draw[gray!27] (0,1.7) -- (5.95,1.7);
\node[anchor=east] at (0,1.7) {0.5};
\node[anchor=north] at (2.975,0) {0.5};
\draw[gray!27] (0,2.55) -- (5.95,2.55);
\node[anchor=east] at (0,2.55) {0.75};
\node[anchor=north] at (4.4625,0) {0.75};
\draw[gray!27] (0,3.4) -- (5.95,3.4);
\node[anchor=east] at (0,3.4) {1};
\node[anchor=north] at (5.95,0) {1};
\draw[navy,line width=1.1pt,solid] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0001) (0.139,0.0005) (0.186,0.0015) (0.232,0.0037) (0.279,0.0074) (0.325,0.0135) (0.372,0.0223) (0.418,0.0348) (0.465,0.0515) (0.511,0.0730) (0.558,0.1001) (0.604,0.1331) (0.651,0.1727) (0.697,0.2190) (0.744,0.2725) (0.790,0.3333) (0.837,0.4012) (0.883,0.4763) (0.930,0.5583) (0.976,0.6468) (1.023,0.7414) (1.069,0.8414) (1.116,0.9463) (1.162,1.0553) (1.209,1.1675) (1.255,1.2823) (1.302,1.3986) (1.348,1.5158) (1.395,1.6328) (1.441,1.7490) (1.488,1.8636) (1.534,1.9758) (1.580,2.0850) (1.627,2.1906) (1.673,2.2922) (1.720,2.3893) (1.766,2.4816) (1.813,2.5688) (1.859,2.6508) (1.906,2.7274) (1.952,2.7986) (1.999,2.8644) (2.045,2.9250) (2.092,2.9805) (2.138,3.0310) (2.185,3.0767) (2.231,3.1180) (2.278,3.1550) (2.324,3.1881) (2.371,3.2174) (2.417,3.2434) (2.464,3.2662) (2.510,3.2862) (2.557,3.3037) (2.603,3.3188) (2.650,3.3318) (2.696,3.3430) (2.743,3.3526) (2.789,3.3608) (2.836,3.3677) (2.882,3.3735) (2.929,3.3783) (2.975,3.3824) (3.021,3.3858) (3.068,3.3886) (3.114,3.3909) (3.161,3.3927) (3.207,3.3942) (3.254,3.3955) (3.300,3.3964) (3.347,3.3972) (3.393,3.3979) (3.440,3.3984) (3.486,3.3987) (3.533,3.3990) (3.579,3.3993) (3.626,3.3995) (3.672,3.3996) (3.719,3.3997) (3.765,3.3998) (3.812,3.3998) (3.858,3.3999) (3.905,3.3999) (3.951,3.3999) (3.998,3.4000) (4.044,3.4000) (4.091,3.4000) (4.137,3.4000) (4.184,3.4000) (4.230,3.4000) (4.277,3.4000) (4.323,3.4000) (4.370,3.4000) (4.416,3.4000) (4.463,3.4000) (4.509,3.4000) (4.555,3.4000) (4.602,3.4000) (4.648,3.4000) (4.695,3.4000) (4.741,3.4000) (4.788,3.4000) (4.834,3.4000) (4.881,3.4000) (4.927,3.4000) (4.974,3.4000) (5.020,3.4000) (5.067,3.4000) (5.113,3.4000) (5.160,3.4000) (5.206,3.4000) (5.253,3.4000) (5.299,3.4000) (5.346,3.4000) (5.392,3.4000) (5.439,3.4000) (5.485,3.4000) (5.532,3.4000) (5.578,3.4000) (5.625,3.4000) (5.671,3.4000) (5.718,3.4000) (5.764,3.4000) (5.811,3.4000) (5.857,3.4000) (5.904,3.4000) (5.950,3.4000)};
\draw[pine,line width=1.1pt,dashed] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0001) (0.558,0.0001) (0.604,0.0002) (0.651,0.0003) (0.697,0.0006) (0.744,0.0009) (0.790,0.0014) (0.837,0.0021) (0.883,0.0030) (0.930,0.0044) (0.976,0.0061) (1.023,0.0084) (1.069,0.0114) (1.116,0.0152) (1.162,0.0200) (1.209,0.0260) (1.255,0.0332) (1.302,0.0420) (1.348,0.0526) (1.395,0.0651) (1.441,0.0798) (1.488,0.0970) (1.534,0.1168) (1.580,0.1395) (1.627,0.1653) (1.673,0.1945) (1.720,0.2272) (1.766,0.2636) (1.813,0.3039) (1.859,0.3481) (1.906,0.3965) (1.952,0.4489) (1.999,0.5056) (2.045,0.5663) (2.092,0.6312) (2.138,0.7000) (2.185,0.7726) (2.231,0.8489) (2.278,0.9285) (2.324,1.0113) (2.371,1.0969) (2.417,1.1849) (2.464,1.2750) (2.510,1.3669) (2.557,1.4600) (2.603,1.5540) (2.650,1.6484) (2.696,1.7428) (2.743,1.8368) (2.789,1.9298) (2.836,2.0216) (2.882,2.1118) (2.929,2.1999) (2.975,2.2856) (3.021,2.3686) (3.068,2.4487) (3.114,2.5255) (3.161,2.5990) (3.207,2.6690) (3.254,2.7352) (3.300,2.7977) (3.347,2.8564) (3.393,2.9112) (3.440,2.9623) (3.486,3.0095) (3.533,3.0532) (3.579,3.0932) (3.626,3.1297) (3.672,3.1630) (3.719,3.1931) (3.765,3.2202) (3.812,3.2445) (3.858,3.2662) (3.905,3.2854) (3.951,3.3024) (3.998,3.3173) (4.044,3.3303) (4.091,3.3416) (4.137,3.3514) (4.184,3.3597) (4.230,3.3669) (4.277,3.3729) (4.323,3.3781) (4.370,3.3823) (4.416,3.3859) (4.463,3.3888) (4.509,3.3912) (4.555,3.3931) (4.602,3.3947) (4.648,3.3960) (4.695,3.3970) (4.741,3.3977) (4.788,3.3983) (4.834,3.3988) (4.881,3.3991) (4.927,3.3994) (4.974,3.3996) (5.020,3.3997) (5.067,3.3998) (5.113,3.3999) (5.160,3.3999) (5.206,3.3999) (5.253,3.4000) (5.299,3.4000) (5.346,3.4000) (5.392,3.4000) (5.439,3.4000) (5.485,3.4000) (5.532,3.4000) (5.578,3.4000) (5.625,3.4000) (5.671,3.4000) (5.718,3.4000) (5.764,3.4000) (5.811,3.4000) (5.857,3.4000) (5.904,3.4000) (5.950,3.4000)};
\draw[clay,line width=1.1pt,dash dot] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0000) (0.558,0.0000) (0.604,0.0000) (0.651,0.0000) (0.697,0.0000) (0.744,0.0001) (0.790,0.0001) (0.837,0.0001) (0.883,0.0002) (0.930,0.0003) (0.976,0.0004) (1.023,0.0006) (1.069,0.0009) (1.116,0.0012) (1.162,0.0017) (1.209,0.0023) (1.255,0.0030) (1.302,0.0040) (1.348,0.0053) (1.395,0.0069) (1.441,0.0088) (1.488,0.0112) (1.534,0.0141) (1.580,0.0177) (1.627,0.0219) (1.673,0.0271) (1.720,0.0331) (1.766,0.0403) (1.813,0.0486) (1.859,0.0584) (1.906,0.0697) (1.952,0.0827) (1.999,0.0976) (2.045,0.1146) (2.092,0.1338) (2.138,0.1555) (2.185,0.1798) (2.231,0.2069) (2.278,0.2370) (2.324,0.2703) (2.371,0.3068) (2.417,0.3468) (2.464,0.3905) (2.510,0.4377) (2.557,0.4888) (2.603,0.5436) (2.650,0.6023) (2.696,0.6648) (2.743,0.7310) (2.789,0.8010) (2.836,0.8745) (2.882,0.9513) (2.929,1.0314) (2.975,1.1144) (3.021,1.2001) (3.068,1.2882) (3.114,1.3784) (3.161,1.4702) (3.207,1.5632) (3.254,1.6572) (3.300,1.7516) (3.347,1.8460) (3.393,1.9400) (3.440,2.0331) (3.486,2.1250) (3.533,2.2151) (3.579,2.3031) (3.626,2.3887) (3.672,2.4715) (3.719,2.5511) (3.765,2.6274) (3.812,2.7000) (3.858,2.7688) (3.905,2.8337) (3.951,2.8944) (3.998,2.9511) (4.044,3.0035) (4.091,3.0519) (4.137,3.0961) (4.184,3.1364) (4.230,3.1728) (4.277,3.2055) (4.323,3.2347) (4.370,3.2605) (4.416,3.2832) (4.463,3.3030) (4.509,3.3202) (4.555,3.3349) (4.602,3.3474) (4.648,3.3580) (4.695,3.3668) (4.741,3.3740) (4.788,3.3800) (4.834,3.3848) (4.881,3.3886) (4.927,3.3916) (4.974,3.3939) (5.020,3.3956) (5.067,3.3970) (5.113,3.3979) (5.160,3.3986) (5.206,3.3991) (5.253,3.3994) (5.299,3.3997) (5.346,3.3998) (5.392,3.3999) (5.439,3.3999) (5.485,3.4000) (5.532,3.4000) (5.578,3.4000) (5.625,3.4000) (5.671,3.4000) (5.718,3.4000) (5.764,3.4000) (5.811,3.4000) (5.857,3.4000) (5.904,3.4000) (5.950,3.4000)};
\draw[violet,line width=1.1pt,densely dotted] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0000) (0.558,0.0000) (0.604,0.0000) (0.651,0.0000) (0.697,0.0000) (0.744,0.0000) (0.790,0.0000) (0.837,0.0000) (0.883,0.0000) (0.930,0.0000) (0.976,0.0000) (1.023,0.0000) (1.069,0.0000) (1.116,0.0000) (1.162,0.0000) (1.209,0.0000) (1.255,0.0000) (1.302,0.0000) (1.348,0.0000) (1.395,0.0000) (1.441,0.0000) (1.488,0.0000) (1.534,0.0000) (1.580,0.0000) (1.627,0.0000) (1.673,0.0000) (1.720,0.0000) (1.766,0.0000) (1.813,0.0000) (1.859,0.0000) (1.906,0.0000) (1.952,0.0000) (1.999,0.0001) (2.045,0.0001) (2.092,0.0001) (2.138,0.0002) (2.185,0.0002) (2.231,0.0003) (2.278,0.0004) (2.324,0.0005) (2.371,0.0007) (2.417,0.0010) (2.464,0.0013) (2.510,0.0016) (2.557,0.0021) (2.603,0.0028) (2.650,0.0036) (2.696,0.0045) (2.743,0.0058) (2.789,0.0073) (2.836,0.0091) (2.882,0.0114) (2.929,0.0142) (2.975,0.0176) (3.021,0.0217) (3.068,0.0265) (3.114,0.0323) (3.161,0.0392) (3.207,0.0474) (3.254,0.0570) (3.300,0.0682) (3.347,0.0812) (3.393,0.0963) (3.440,0.1138) (3.486,0.1338) (3.533,0.1566) (3.579,0.1826) (3.626,0.2119) (3.672,0.2450) (3.719,0.2820) (3.765,0.3233) (3.812,0.3690) (3.858,0.4195) (3.905,0.4750) (3.951,0.5356) (3.998,0.6014) (4.044,0.6726) (4.091,0.7492) (4.137,0.8312) (4.184,0.9184) (4.230,1.0107) (4.277,1.1078) (4.323,1.2094) (4.370,1.3150) (4.416,1.4242) (4.463,1.5364) (4.509,1.6510) (4.555,1.7672) (4.602,1.8842) (4.648,2.0014) (4.695,2.1177) (4.741,2.2325) (4.788,2.3447) (4.834,2.4537) (4.881,2.5586) (4.927,2.6586) (4.974,2.7532) (5.020,2.8417) (5.067,2.9237) (5.113,2.9988) (5.160,3.0667) (5.206,3.1275) (5.253,3.1810) (5.299,3.2273) (5.346,3.2669) (5.392,3.2999) (5.439,3.3270) (5.485,3.3485) (5.532,3.3652) (5.578,3.3777) (5.625,3.3865) (5.671,3.3926) (5.718,3.3963) (5.764,3.3985) (5.811,3.3995) (5.857,3.3999) (5.904,3.4000) (5.950,3.4000)};
\draw[graytext] (0,3.4)--(0,0)--(5.95,0);
\node[anchor=north] at (3,-.42) {Visible probability $p$};
\end{scope}
\begin{scope}[shift={(7.3,0)}]
\node[anchor=west,text=navy] at (-.24,3.94) {\bfseries Pivotal question blocked};
\draw[gray!27] (0,0) -- (5.95,0);
\node[anchor=east] at (0,0) {0\%};
\node[anchor=north] at (0,0) {0};
\draw[gray!27] (0,0.85) -- (5.95,0.85);
\node[anchor=east] at (0,0.85) {1\%};
\node[anchor=north] at (1.4875,0) {0.25};
\draw[gray!27] (0,1.7) -- (5.95,1.7);
\node[anchor=east] at (0,1.7) {2\%};
\node[anchor=north] at (2.975,0) {0.5};
\draw[gray!27] (0,2.55) -- (5.95,2.55);
\node[anchor=east] at (0,2.55) {3\%};
\node[anchor=north] at (4.4625,0) {0.75};
\draw[gray!27] (0,3.4) -- (5.95,3.4);
\node[anchor=east] at (0,3.4) {4\%};
\node[anchor=north] at (5.95,0) {1};
\draw[navy,line width=1.1pt,solid] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0000) (0.558,0.0000) (0.604,0.0000) (0.651,0.0000) (0.697,0.0000) (0.744,0.0000) (0.790,0.0000) (0.837,0.0000) (0.883,0.0000) (0.930,0.0000) (0.976,0.0000) (1.023,0.0000) (1.069,0.0000) (1.116,0.0000) (1.162,0.0000) (1.209,0.0000) (1.255,0.0000) (1.302,0.0000) (1.348,0.0000) (1.395,0.0000) (1.441,0.0000) (1.488,0.0000) (1.534,0.0000) (1.580,0.0000) (1.627,0.0000) (1.673,0.0000) (1.720,0.0000) (1.766,0.0000) (1.813,0.0000) (1.859,0.0000) (1.906,0.0000) (1.952,0.0000) (1.999,0.0000) (2.045,0.0000) (2.092,0.0000) (2.138,0.0000) (2.185,0.0000) (2.231,0.0000) (2.278,0.0000) (2.324,0.0000) (2.371,0.0000) (2.417,0.0000) (2.464,0.0000) (2.510,0.0000) (2.557,0.0000) (2.603,0.0000) (2.650,0.0000) (2.696,0.0000) (2.743,0.0000) (2.789,0.0000) (2.836,0.0000) (2.882,0.0000) (2.929,0.0000) (2.975,0.0000) (3.021,0.0000) (3.068,0.0000) (3.114,0.0000) (3.161,0.0000) (3.207,0.0000) (3.254,0.0000) (3.300,0.0000) (3.347,0.0000) (3.393,0.0000) (3.440,0.0000) (3.486,0.0000) (3.533,0.0000) (3.579,0.0000) (3.626,0.0000) (3.672,0.0000) (3.719,0.0000) (3.765,0.0000) (3.812,0.0000) (3.858,0.0000) (3.905,0.0000) (3.951,0.0000) (3.998,0.0000) (4.044,0.0000) (4.091,0.0000) (4.137,0.0000) (4.184,0.0000) (4.230,0.0000) (4.277,0.0000) (4.323,0.0000) (4.370,0.0000) (4.416,0.0000) (4.463,0.0000) (4.509,0.0000) (4.555,0.0000) (4.602,0.0000) (4.648,0.0000) (4.695,0.0000) (4.741,0.0000) (4.788,0.0000) (4.834,0.0000) (4.881,0.0000) (4.927,0.0000) (4.974,0.0000) (5.020,0.0000) (5.067,0.0000) (5.113,0.0000) (5.160,0.0000) (5.206,0.0000) (5.253,0.0000) (5.299,0.0000) (5.346,0.0000) (5.392,0.0000) (5.439,0.0000) (5.485,0.0000) (5.532,0.0000) (5.578,0.0000) (5.625,0.0000) (5.671,0.0000) (5.718,0.0000) (5.764,0.0000) (5.811,0.0000) (5.857,0.0000) (5.904,0.0000) (5.950,0.0000)};
\draw[pine,line width=1.1pt,dashed] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0001) (0.372,0.0002) (0.418,0.0005) (0.465,0.0010) (0.511,0.0019) (0.558,0.0033) (0.604,0.0055) (0.651,0.0088) (0.697,0.0135) (0.744,0.0201) (0.790,0.0291) (0.837,0.0410) (0.883,0.0565) (0.930,0.0762) (0.976,0.1009) (1.023,0.1314) (1.069,0.1683) (1.116,0.2123) (1.162,0.2640) (1.209,0.3238) (1.255,0.3918) (1.302,0.4681) (1.348,0.5520) (1.395,0.6428) (1.441,0.7390) (1.488,0.8389) (1.534,0.9403) (1.580,1.0405) (1.627,1.1367) (1.673,1.2259) (1.720,1.3053) (1.766,1.3721) (1.813,1.4240) (1.859,1.4592) (1.906,1.4766) (1.952,1.4756) (1.999,1.4566) (2.045,1.4205) (2.092,1.3687) (2.138,1.3033) (2.185,1.2267) (2.231,1.1415) (2.278,1.0504) (2.324,0.9559) (2.371,0.8605) (2.417,0.7663) (2.464,0.6754) (2.510,0.5890) (2.557,0.5085) (2.603,0.4346) (2.650,0.3677) (2.696,0.3080) (2.743,0.2555) (2.789,0.2099) (2.836,0.1707) (2.882,0.1375) (2.929,0.1097) (2.975,0.0867) (3.021,0.0678) (3.068,0.0525) (3.114,0.0403) (3.161,0.0306) (3.207,0.0230) (3.254,0.0172) (3.300,0.0126) (3.347,0.0092) (3.393,0.0067) (3.440,0.0048) (3.486,0.0034) (3.533,0.0023) (3.579,0.0016) (3.626,0.0011) (3.672,0.0007) (3.719,0.0005) (3.765,0.0003) (3.812,0.0002) (3.858,0.0001) (3.905,0.0001) (3.951,0.0001) (3.998,0.0000) (4.044,0.0000) (4.091,0.0000) (4.137,0.0000) (4.184,0.0000) (4.230,0.0000) (4.277,0.0000) (4.323,0.0000) (4.370,0.0000) (4.416,0.0000) (4.463,0.0000) (4.509,0.0000) (4.555,0.0000) (4.602,0.0000) (4.648,0.0000) (4.695,0.0000) (4.741,0.0000) (4.788,0.0000) (4.834,0.0000) (4.881,0.0000) (4.927,0.0000) (4.974,0.0000) (5.020,0.0000) (5.067,0.0000) (5.113,0.0000) (5.160,0.0000) (5.206,0.0000) (5.253,0.0000) (5.299,0.0000) (5.346,0.0000) (5.392,0.0000) (5.439,0.0000) (5.485,0.0000) (5.532,0.0000) (5.578,0.0000) (5.625,0.0000) (5.671,0.0000) (5.718,0.0000) (5.764,0.0000) (5.811,0.0000) (5.857,0.0000) (5.904,0.0000) (5.950,0.0000)};
\draw[clay,line width=1.1pt,dash dot] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0001) (0.558,0.0002) (0.604,0.0003) (0.651,0.0005) (0.697,0.0008) (0.744,0.0012) (0.790,0.0019) (0.837,0.0028) (0.883,0.0041) (0.930,0.0058) (0.976,0.0080) (1.023,0.0110) (1.069,0.0149) (1.116,0.0198) (1.162,0.0261) (1.209,0.0339) (1.255,0.0436) (1.302,0.0555) (1.348,0.0699) (1.395,0.0872) (1.441,0.1079) (1.488,0.1324) (1.534,0.1612) (1.580,0.1947) (1.627,0.2336) (1.673,0.2782) (1.720,0.3292) (1.766,0.3870) (1.813,0.4522) (1.859,0.5252) (1.906,0.6065) (1.952,0.6964) (1.999,0.7952) (2.045,0.9031) (2.092,1.0201) (2.138,1.1463) (2.185,1.2813) (2.231,1.4248) (2.278,1.5759) (2.324,1.7338) (2.371,1.8971) (2.417,2.0642) (2.464,2.2332) (2.510,2.4016) (2.557,2.5667) (2.603,2.7256) (2.650,2.8750) (2.696,3.0113) (2.743,3.1311) (2.789,3.2311) (2.836,3.3081) (2.882,3.3593) (2.929,3.3827) (2.975,3.3767) (3.021,3.3407) (3.068,3.2749) (3.114,3.1805) (3.161,3.0595) (3.207,2.9145) (3.254,2.7491) (3.300,2.5673) (3.347,2.3733) (3.393,2.1715) (3.440,1.9664) (3.486,1.7621) (3.533,1.5624) (3.579,1.3706) (3.626,1.1895) (3.672,1.0212) (3.719,0.8671) (3.765,0.7281) (3.812,0.6046) (3.858,0.4964) (3.905,0.4028) (3.951,0.3231) (3.998,0.2561) (4.044,0.2005) (4.091,0.1550) (4.137,0.1183) (4.184,0.0892) (4.230,0.0663) (4.277,0.0486) (4.323,0.0351) (4.370,0.0250) (4.416,0.0175) (4.463,0.0121) (4.509,0.0082) (4.555,0.0055) (4.602,0.0036) (4.648,0.0023) (4.695,0.0014) (4.741,0.0009) (4.788,0.0005) (4.834,0.0003) (4.881,0.0002) (4.927,0.0001) (4.974,0.0001) (5.020,0.0000) (5.067,0.0000) (5.113,0.0000) (5.160,0.0000) (5.206,0.0000) (5.253,0.0000) (5.299,0.0000) (5.346,0.0000) (5.392,0.0000) (5.439,0.0000) (5.485,0.0000) (5.532,0.0000) (5.578,0.0000) (5.625,0.0000) (5.671,0.0000) (5.718,0.0000) (5.764,0.0000) (5.811,0.0000) (5.857,0.0000) (5.904,0.0000) (5.950,0.0000)};
\draw[violet,line width=1.1pt,densely dotted] plot coordinates {(0.000,0.0000) (0.046,0.0000) (0.093,0.0000) (0.139,0.0000) (0.186,0.0000) (0.232,0.0000) (0.279,0.0000) (0.325,0.0000) (0.372,0.0000) (0.418,0.0000) (0.465,0.0000) (0.511,0.0000) (0.558,0.0000) (0.604,0.0000) (0.651,0.0000) (0.697,0.0000) (0.744,0.0000) (0.790,0.0000) (0.837,0.0000) (0.883,0.0000) (0.930,0.0000) (0.976,0.0000) (1.023,0.0000) (1.069,0.0000) (1.116,0.0000) (1.162,0.0000) (1.209,0.0000) (1.255,0.0000) (1.302,0.0000) (1.348,0.0000) (1.395,0.0000) (1.441,0.0000) (1.488,0.0000) (1.534,0.0000) (1.580,0.0000) (1.627,0.0001) (1.673,0.0001) (1.720,0.0001) (1.766,0.0002) (1.813,0.0003) (1.859,0.0004) (1.906,0.0005) (1.952,0.0007) (1.999,0.0010) (2.045,0.0014) (2.092,0.0019) (2.138,0.0025) (2.185,0.0034) (2.231,0.0045) (2.278,0.0060) (2.324,0.0079) (2.371,0.0103) (2.417,0.0133) (2.464,0.0171) (2.510,0.0219) (2.557,0.0278) (2.603,0.0351) (2.650,0.0440) (2.696,0.0549) (2.743,0.0681) (2.789,0.0841) (2.836,0.1032) (2.882,0.1259) (2.929,0.1529) (2.975,0.1845) (3.021,0.2216) (3.068,0.2645) (3.114,0.3139) (3.161,0.3704) (3.207,0.4343) (3.254,0.5058) (3.300,0.5851) (3.347,0.6719) (3.393,0.7655) (3.440,0.8649) (3.486,0.9688) (3.533,1.0752) (3.579,1.1816) (3.626,1.2855) (3.672,1.3836) (3.719,1.4728) (3.765,1.5499) (3.812,1.6119) (3.858,1.6560) (3.905,1.6802) (3.951,1.6832) (3.998,1.6643) (4.044,1.6239) (4.091,1.5632) (4.137,1.4842) (4.184,1.3896) (4.230,1.2826) (4.277,1.1668) (4.323,1.0457) (4.370,0.9232) (4.416,0.8024) (4.463,0.6864) (4.509,0.5776) (4.555,0.4778) (4.602,0.3884) (4.648,0.3100) (4.695,0.2427) (4.741,0.1863) (4.788,0.1400) (4.834,0.1029) (4.881,0.0738) (4.927,0.0517) (4.974,0.0352) (5.020,0.0233) (5.067,0.0149) (5.113,0.0092) (5.160,0.0055) (5.206,0.0031) (5.253,0.0017) (5.299,0.0009) (5.346,0.0004) (5.392,0.0002) (5.439,0.0001) (5.485,0.0000) (5.532,0.0000) (5.578,0.0000) (5.625,0.0000) (5.671,0.0000) (5.718,0.0000) (5.764,0.0000) (5.811,0.0000) (5.857,0.0000) (5.904,0.0000) (5.950,0.0000)};
\draw[graytext] (0,3.4)--(0,0)--(5.95,0);
\node[anchor=north] at (3,-.42) {Visible probability $p$};
\end{scope}
\draw[navy,line width=1.15pt,solid] (1,-1.31)--(1.68,-1.31);
\node[anchor=west] at (1.7,-1.31) {Stage 1};
\draw[pine,line width=1.15pt,dashed] (4.2,-1.31)--(4.88,-1.31);
\node[anchor=west] at (4.9,-1.31) {Stage 2};
\draw[clay,line width=1.15pt,dash dot] (7.4,-1.31)--(8.08,-1.31);
\node[anchor=west] at (8.1,-1.31) {Stage 3};
\draw[violet,line width=1.15pt,densely dotted] (10.600000000000001,-1.31)--(11.280000000000001,-1.31);
\node[anchor=west] at (11.3,-1.31) {Stage 4};
\end{tikzpicture}
\caption{Exact iid-mask recursions for four stages of four blocks each, with 64 leaves per block. Left, the probability of learning a block bit from its visible leaves. Right, the probability that a specified site would reveal its block bit but the predictor withholds the answer. Stage one has no earlier blocks to check.}\label{fig:curves}
\end{figure}

At each of five iid reveal rates we independently checked predictions on 16,384 simulated words. At $p=0.2$ the initial six mismatches gave a 95\% Wilson interval that missed the calculated probability $0.000969$. A follow-up with a separate random stream gave 121 mismatches in 131,072 trials, with interval $[0.000773,0.001103]$. Both runs are included.

\paragraph{A direct pivot.}
For the leftmost leaf of a block reveal the whole sibling subtree with zero values at each split on its path, and leave the sibling blank at each copy. Then this leaf equals the root. Adding its value gives a certificate for a known or guessed root. Use this to supply assignments in earlier blocks when asking about later ones.

\begin{table}[ht]
\centering\small
\caption{Valid complete words in 4,096 trials per method, with analytical success probabilities for those methods. Guesses enumerate candidate four-bit stage vectors. The query column is a maximum per word.}\label{tab:decode}
\medskip
\begin{tabular}{lrrrrr}
\toprule
Predictor & Rounds & Guesses & Queries & Valid & Theory\\
\midrule
Exact, isolated & 1 & 0 & 16 & 4,096 & 1\\
Gated, isolated & 1 & 0 & 16 & 1 & .000244\\
Gated & 2 & 0 & 8 & 19 & .003906\\
Gated & 2 & 4 & 40 & 352 & .088135\\
Gated & 2 & 8 & 72 & 1,113 & .282227\\
Gated & 2 & 16 & 136 & 4,096 & 1\\
Gated & 3 & 0 & 12 & 249 & .062500\\
Gated & 4 & 0 & 16 & 4,096 & 1\\
\bottomrule
\end{tabular}
\end{table}

The first two rows of Table~\ref{tab:decode} ask the same simultaneous local questions. In each subsequent method, a round reads the next stage and may speculate one more stage by trying $q$ distinct random guesses for the next four-bit vector. Unread roots at the end are guessed fairly. If $Y\sim\Bin(R,q/16)$ for $R$ rounds, success has probability
$\E 2^{-4\max(0,4-R-Y)}$.
An extra guessed stage is useful only while more stages remain, as handled by the maximum. Conditional on all choices being correct we draw from the true law, and a wrong choice gives a word outside its support. TV equals failure probability for these algorithms. The small example can be defeated by guessing all 16 vectors. The general lower bound increases the number of independent bits in a stage with the width budget.

Using directed rounding for the transition curves at $h=20$, $d=4$, $r=16$ gave a bound of $10^{-10}$ on the withholding probability for every stage and count. This required $67{,}108{,}864$ sites. It is a bound evaluated by a recursion. No full words of that length were generated.

\subsection{The local objective on overlapping distributions}
We enumerated the weights of all questions in Theorem~\ref{thm:local} on 23 pairs of binary block laws of lengths four through seven. They include dense, almost identical, nested and disjoint pairs. We used double precision and fixed prediction tables that need not be compatible across orders. The terminal posterior variance and the sum of its increments agreed to within $3.9\cdot 10^{-10}$ relative error for nonzero values. In 188 combinations of predictor and truth, the largest ratio of $e_jH^2(P_0,P_1)$ to $16 b_jR_j$ for positive denominators was $0.0731$ after rounding.

The method need not beat a uniform question in every experiment. Consider the seven-site product example in the accompanying code with Bernoulli means $(.08,.499,\ldots,.499)$ for the true law and $(.92,.501,\ldots,.501)$ for the alternative. The baseline selects a uniform target and a uniform subset of the remaining sites, draws the context from the equal mixture and uses the same decision rule. With misleading predictions on the six weak positions, output TV was $0.0000128$ for the weighted probe and $0.720$ for the baseline. With misleading predictions on the strong position, the corresponding values were $0.840$ and $0.120$. The local risks in the two settings were $6.86\cdot10^{-6}$ and $0.293$ nats. The theorem is useful at small loss and can be vacuous at large loss.

\paragraph{Capping local computation.}
We also implemented Section~\ref{sec:runtime} for next-token models with a fixed order. For six binary sites consider two Markov chains specified by (initial probability of one, probability of repeating the preceding bit), namely $(0.35,0.8)$ and $(0.75,0.3)$. With the second chain true, an exact predictor and fallback to the first chain, enumeration gives output TV errors $0.63189,0.11449,0.0003274$ for caps $4,32,128$ respectively. In 4,096 simulated calls at cap 32, there were 591 shortages and every accepted probe chose correctly. For two closer chains $(0.485,0.55)$ and $(0.515,0.52)$ the same cap missed the second label with probability $0.98614$, yet the output TV error was $0.05829$. Estimating the label is harder than approximating the word distribution in this case. We checked all 24 cap and predictor settings by enumeration, simulated 32,768 calls at cap 32 and checked the batch interface in 50 further twelve-block experiments.

\section{Related work and limits}\label{sec:related}

\paragraph{Parallel sampling.}
Anari, Gao and Rubinstein \cite{anari} use counting access and hidden affine constraints to obtain a general parallel-round obstruction with exact answers. In our problem the two possible laws in each block are public. Exact answers make even the hardest member of this family a one-round problem. The companion manuscript \cite{adaptive} studies a different source of depth, where the structure itself is unknown and the oracle is exact or uniformly accurate on feasible contexts. The binary example in Section~\ref{sec:tree} is particularly relevant to that distinction.

\paragraph{Approximate oracles.}
Chen and Wang \cite[Section 8]{chen} study masked forward passes with an error criterion at each visible count. A random empirical distribution hides a critical window. Their lower bound charges the total number of queries, whereas ours permits polynomially many parallel questions and counts adaptive rounds. We use their type of loss guarantee, strengthened on our lower-bound family to every target site. Kou and Wang \cite[Section 3 and Appendix A]{kou} already give a cube-root parallel lower bound up to logarithmic factors for a class of continuous diffusion problems. Their mechanism of hiding independent later blocks behind tests on earlier ones and their simulation lemma are central here. Our discrete reveal events, length and accuracy tradeoff, and matching upper bound for arbitrary pairs of block laws are additional parts of the result.

Tyagi \cite{gaussian} separates exact from regression-accurate Gaussian score queries with a sublinear query budget. This rules out treating the general observation that an accurate predictor can require more rounds as new. Our question concerns masks on discrete data at polynomial width, a different loss condition and a change to the training experiment. Work on independent masked updates \cite{wen,plan,hidden} and restricted circuit classes \cite{revision} addresses different limitations on what is possible within one round. We allow arbitrary local decisions and can discard every proposal made in previous rounds.

\paragraph{Training masks.}
Cai and Shi \cite{cai} study recovery under masked-block loss with coherent models. Zhang et al.\ \cite{coding} study coding overhead from potentially inconsistent single-site predictions and identify the role of gaps in reveal rates. Our worst-case separation persists when \emph{all} rates are tested and a slow, accurate sampler is known. It is therefore a computational distinction under oracle access. Training on masks close to a planner's chosen path has direct precedent \cite{planner}. The new issue here is whether a prescribed distribution of masks certifies that an unknown choice can be resolved in a single parallel batch. The result uses more information about the model class than would be available in general language modeling.

\paragraph{Statistical ingredients.}
The proof uses classical facts about two-point testing, posterior variance, and the Hellinger distance. Hellinger subadditivity also underlies identity tests for graphical models \cite{pan}. The local probe uses common prefix mass to choose a single conditional, whose expected error is charged to the original log loss. Its multi-candidate extension uses the established minimum loss-weight rule \cite{tournament}. The tests here compare known candidate laws by querying a predictor. They have no direct observations of the unknown training distribution.

\section{Open questions}
The depth is sharp for copy and split trees. The sibling ratio condition alone permits reveal functions outside the read-once class. Its optimal exponent remains open. For the computational question the companion supplement \emph{When prefix access changes parallel sampling depth} gives a polynomial implementation given sampling and arbitrary masked marginal evaluation. If the sampler has only black-box fixed-order prefix calls, that depth is in general impossible at polynomial call budgets. A sampler reading the code of arbitrary succinct candidate circuits has different information. The complexity in that model remains unresolved.

Finally a guarantee for an objective does not show that a network trained with that objective will reach the required risk. The experiments exercise known prediction rules, including a deliberately adverse one. Demonstrating a training effect would require fitting predictors, verifying their held-out conditional risks under both mask laws and comparing samplers under a common computation budget.

\paragraph{Relation to approximate low-rank prediction.}
The separate interpolation analysis in the supplement uses proposals dominating the required prefixes and suffixes. It distinguishes polynomial work at a stronger accuracy requirement from a finite search at the sharper average conditional divergence scale. Neither result supplies a polynomial-time implementation at the sharp tolerance and optimal depth simultaneously. In particular, the number of oracle calls and the amount of local computation must be accounted for separately.

\end{document}